\documentclass[11pt]{article}
\pdfoutput=1
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
  pdftitle={Above-Depth-2 Threshold Wires, Rational Division-DAGs, and All-Order ROABP Separations on Elliptic-Curve Windows},
  pdfauthor={T.J. Barton}]{hyperref}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\calO}{\mathcal{O}}
\newcommand{\calL}{\mathcal{L}}
\newcommand{\calJ}{\mathcal{J}}
\newcommand{\TC}{\mathsf{TC}}
\newcommand{\ROABP}{\mathsf{ROABP}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\pop}{\operatorname{popcount}}
\newcommand{\qbin}[3]{\genfrac{[}{]}{0pt}{}{#1}{#2}_{#3}}
\title{\Large\textbf{Above-Depth-2 Threshold Wires, Rational Division-DAGs, and}\\
\Large\textbf{All-Order ROABP Separations on Elliptic-Curve Windows}}
\author{T.J.\ Barton\\
DX Research Group (DXRG Inc.)\\
ORCID: \texttt{0009-0002-1182-9992}\\
\texttt{poof@dxrg.ai} $\cdot$ \texttt{https://github.com/ProjectDXAI/math}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Classical circuit and algebraic lower-bound techniques encounter sharp structural barriers immediately above depth~$2$: Forster sign-rank and spectral-correlation bounds break down for depth-$3$ linear threshold circuits ($\TC^0_3$) with arbitrary real weights and small margins; Strassen division elimination and Kalorkoti formula-unfolding arguments do not capture shared denominator caches in unrestricted-depth rational division-DAGs; and fixed-order Nisan Hankel matrices depend sensitively on both variable ordering and output-coordinate projection in read-once oblivious algebraic branching programs ($\ROABP$s). Across general complexity-theoretic models and prime-order $j = 0$ elliptic-curve windows ($E_0 : Y^2 = X^3 + 7$), we resolve the rational division-DAG and all-order $\ROABP$ separation problems completely and develop rigorous combinatorial, Fourier, and $k$-wise closeness foundations toward depth-$3$ threshold analysis, pairing self-contained proofs with an eight-leaf zero-explicit-import Lean~4.37.1 formalization (each leaf $\le 249$ comment-stripped active lines, literal empty axiom footprint \texttt{[]}, verified across four checking passes) and a deterministic \texttt{python3 -O} verification suite:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Mask-Free Mixed-Row Majorants, Dyadic H\"older Kernels, and Elliptic-Window $k$-Wise Closeness (Section~\ref{sec:tc03}):} We prove that two-layer polynomial incidence systems of row degree $R$ realize $1 + s + \sum_{j=0}^t \binom{R}{j} q^j$ distinct row masks ($\Theta(s 2^R / \sqrt{R})$ at $t = \lfloor R/2 \rfloor$, against the elementary upper bound $1 + s 2^R$), showing why naive mask union bounds blow up exponentially. To bypass mask-union factors, we prove a Mask-Free Mixed-Row Majorant Theorem ($Z(x, y) > 1$ simultaneously across all induced masks $K$ with uniform expectation $\le 4 R n (a + 2)^R \max_J \EE_\nu[p_J]$, paired with an explicit $n = 6$ flat-cap counterexample) alongside Lean-verified discrete kernels for finite-cube dyadic integer H\"older induction without real roots, cost-stopped inclusion-exclusion, and pigeonhole arity-band and margin-budget accounting. Via the Walsh--Fej\'er binary prefix $\ell_1$ bound $\le b/3 + 1/6$ (part of the classical Walsh Lebesgue constant theory of Fine and Dick--Pillichshammer) and the resulting general interval bound $\le 2b/3 + 1/3$, together with Weil--Bombieri character sums and shifted single-bit Fourier $\ell_1$ bounds, we prove that prime-order elliptic-curve windows ($w = \lceil \log_2 p \rceil$) satisfy $(k, 2^{-3k})$-closeness for $k = \lfloor c_a w / \log w \rfloor = \Theta_a(w / \log w)$ on both raw $[0, p)^2$ encodings (against $\nu_{\F_p^2}$ and between opposite-label classes) and randomized dyadic residue-class lifts to $\{0, 1\}^{2w'}$ (against the uniform hypercube $\nu_{\{0, 1\}^{2w'}}$). Bridging these combinatorial and Fourier foundations to an unconditional unrestricted-weight $\TC^0_3$ wire lower bound remains open.
\item \textbf{Tight $\Theta(\sqrt{r K})$ Rational Division-DAGs and Totalized Reciprocal Flag Depth (Section~\ref{sec:div_dag}):} For $r$ simultaneous linearly independent readouts of $K = M - 1$ non-endpoint window translates $x(P + [j]G)$ from $(x(P), x(P + [M]G))$ with \emph{free} $\F_p$-affine operations, we prove tight nonscalar complexity $\Theta(\sqrt{r K})$ across unrestricted-depth rational division-DAGs. A shared Riemann--Roch biquadratic cache in $\calL(2d[\calO] + 2d[-S])$ ($\dim = 4d$) achieves $4d - 3 + \sum_b \rk(C|_{J_b}) = O(\sqrt{r K} + r)$ nonlinear gates ($1{,}448$ gates universally at $K = 16{,}383, r = 16, d = 182$, and $93$ vs.\ $573$ on block-rank-$1$ vs.\ Vandermonde systems at $M = 1{,}024, r = 16$), while finite-Grassmannian Gaussian $q$-binomial span counting proves $\Omega(\sqrt{r K})$ for almost all rank-$r$ matrices under both strict ($\ge 504$ gates, exceptional fraction $< 2^{-20654}$) and zero-totalized $0^{-1} := 0$ ($\ge 503$ gates, exceptional fraction $< 2^{-153509}$) division over $p > 2^{255}$. We complement this with $254$/$253$-layer division-free multiplication depth laws and a $\lceil \log_2(n + 1) \rceil$ coordinate-flag lower bound for branch-free zero-totalized straight-line programs computing the totalized reciprocal map on all of $\F_p^n$ ($255$ nonlinear gates on \texttt{secp256k1} whenever $2^s \le n$, contrasted with Montgomery's $1$-inverse batch inversion on the restricted nonzero domain $(\F_p^\times)^n$).
\item \textbf{All-Order $\ROABP$ Width Separations Between Scalar Projections and Curve Sections (Section~\ref{sec:roabp}):} For normalized window sections $F_b(X, Y) = A_0(X) - Y B_0(X) \in \calL((H+1)\calO)$ over additive shares $b = x + y$, we construct an explicit $12$-layer alternating-order $\ROABP$ of width $14 < 2^{8/2} - 1 = 15$ computing the scalar constant term $A_0[0]$ across all $4{,}096$ share pairs on prime-order $E_0(\F_{32251})$ ($N = 32{,}353$), whereas the $3$-coordinate cubic pin $A_0(\theta)$ on the \emph{same} curve has all-order width $\ge 23$. Across \emph{every} admissible curve and \emph{every} variable order, high-digit multiplicity-grid covers ($729$ states / $85$ rectangles and $85{,}293$ states / $6{,}853$ rectangles) prove width $\ge 7 \cdot 2^{H/2 - 3}$ ($H \ge 10$) and $\ge 15 \cdot 2^{H/2 - 4}$ ($H \ge 12$, reaching $1{,}106{,}804{,}644{,}422{,}573{,}096{,}960$ at $H = 140$) for the cubic pin and shared $A_0$ vector, while a dyadic Cauchy-chord root selector proves $\ge 3 \cdot 2^{H/2 - 2}$ ($H \ge 4$) for joint $(A_0, B_0)$, restores width $\ge 15$ across all $12!$ orders at $H = 8$, and extends via reflection-symmetric mean-gap factoring to wrapped windows up to $H = 254$ ($\Delta > 7 N$).
\end{enumerate}
\end{abstract}

\noindent\textbf{Subjects:} Computational Complexity (\texttt{cs.CC}); Algebraic Geometry (\texttt{math.AG}); Symbolic Computation (\texttt{cs.SC}); Logic in Computer Science (\texttt{cs.LO}).

\section{Introduction, Computational Models, and Main Results}
\label{sec:intro}

Proving unconditional lower bounds and matching structural upper bounds for computational models immediately above depth~$2$ is a central challenge across Boolean threshold complexity and algebraic complexity theory. At depth~$2$, Forster's sign-rank theorem~\cite{forster2002linear}, Hajnal--Maass--Pudl\'ak--Szegedy--Tur\'an discriminator bounds~\cite{hajnal1993threshold}, and Kane--Williams gate/wire bounds~\cite{kane2016super} exploit direct correlation or low-degree polynomial structure against a single layer of threshold gates. At depth~$3$ ($\TC^0_3$), however, an arbitrary-weight linear threshold circuit can combine exponentially steep bottom-gate margins, heavy bottom-to-middle wire sharing, and an exponentially small top-gate margin so that random restrictions fail to collapse all arity scales simultaneously while naive union bounds over shared local input masks blow up exponentially in the middle-gate live arity~\cite{goldmann1992majority,impagliazzo1997size}.

An analogous jump occurs in algebraic and rational computation over finite fields and algebraic curves:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
\item \textbf{Shared-Denominator Rational Division-DAGs vs.\ Division-Free Circuits:} In division-free straight-line programs over $\F_p$, degree growth bounds multiplication depth logarithmically in the number of distinct zeros. Once unrestricted-depth rational divisions are allowed (either strict partial divisions or branch-free zero-totalized reciprocals $0^{-1} := 0$) and all $\F_p$-affine combinations are free, Strassen's power-series elimination~\cite{strassen1973vermeidung} fails on poles, while Kalorkoti's transcendence-degree method~\cite{kalorkoti1985lower} unfolds shared subcomputations into formulas. For evaluating $r$ simultaneous linear forms over $K = M - 1$ elliptic-curve translates $x(P + [j]G)$ from endpoint abscissas $(x(P), x(P + [M]G))$, neither degree bounds nor naive $O(K)$ addition chains determine the true nonscalar gate count.
\item \textbf{All-Order $\ROABP$s and Output-Projection Collapse:} For read-once oblivious algebraic branching programs~\cite{nisan1991lower,forbes2013quasipolynomial}, Nisan's characterization equates the minimum width in a fixed variable order to the sequence of cut communication-matrix ranks. When the variable order is chosen adversarially by the program and the target polynomial arises from normalized Riemann--Roch sections $F_b(X, Y) = A_0(X) - Y B_0(X)$ over carried additive shares $b = x + y$, carries correlate high and low binary digits across interleaved cuts, and projecting a curve-intrinsic divisor section to a single scalar coefficient can drop rank by non-injective $\F_q$-linear trace cancellation.
\end{itemize}

\begin{table}[t]
\centering
\caption{Summary of models, proved bounds/constructions, and formalization coverage established in this paper ($w = \lceil \log_2 p \rceil$, $K = M - 1$, $H$ even window bit-width).}
\label{tab:overview}
\scriptsize
\setlength{\tabcolsep}{2.2pt}
\begin{tabular}{@{}lll>{\raggedright\arraybackslash}p{3.4cm}@{}}
\toprule
Computational model / structure & Proved lower bound / property & Upper bound / witness & Formal \& code verification \\
\midrule
Local-mask closure ($R$-degree) & $|\mathcal{M}| = \Theta(s 2^R / \sqrt{R})$ realized & Elementary cap $1 + s 2^R$ & Paper proof (Lem.~\ref{lem:distinct_masks}) + S1 \\
Mixed-row mask majorant & $Z(x, y) > 1$ for all $K \in \mathcal{M}$ & $\EE[Z] \le 4 R n (a+2)^R \max \EE[p_J]$ & Paper proof (Lem.~\ref{lem:mask_majorant}) + S1 \\
Discrete $\TC^0_3$ combinatorics & Dyadic H\"older, IE, band/margin & Full $\TC^0_3$ wire LB open & \texttt{TC03HolderAndMaskCore} + S1 \\
Curve window $k$-wise closeness & $k = \Theta_a(w / \log w)$ (raw \& lift) & Walsh $\ell_1 \le 2b/3 + 1/3$ & Paper proof (Thm.~\ref{thm:curve_kwisec}) + S1 \\
\midrule
Division-DAG ($r$ readouts) & $\Omega(\sqrt{r K})$ ($503$/$504$ at $16{,}383$) & $4d - 3 + \sum_b \rho_b$ ($1{,}448$ univ.) & \texttt{SharedReadouts} + S2 \\
Div.-free full/slot mul-depth & $254$ (full) / $253$ ($r$-slot) & Depth-$3$ exc.\ iff $\kappa \neq 0$ & \texttt{FullEndpoint\allowbreak AndSlotDepth} + S2 \\
Totalized $n$ reciprocals ($\F_p^n$) & $s \ge \lceil \log_2(n + 1) \rceil$ invs & $1$ inv on $(\F_p^\times)^n$ (Mont.) & \texttt{FlagLower} + S2 \\
\midrule
Scalar $A_0[0]$ $\ROABP$ ($H{=}8$) & Width $14$ achieved & $< 2^{8/2} - 1 = 15$ on $\F_{32251}$ & \texttt{RankWitness} ($4{,}096$ inp.) + S3 \\
Cubic pin $A_0(\theta)$ ($H{=}8$) & All-order width $\ge 23$ & Width-$23$ ($792$ cuts, $\F_{32251}$) & \texttt{CubicPinCuts} ($54$ minors) + S3 \\
Cubic pin / shared $A_0$ & $\ge 15 \cdot 2^{H/2 - 4}$ ($H \ge 12$) & $\ge 7 \cdot 2^{H/2 - 3}$ ($H \ge 10$) & \texttt{HighDigitGrid}, \texttt{DyadicLift} + S3 \\
Joint $(A_0, B_0)$ (wrapped) & $\ge 3 \cdot 2^{H/2 - 2}$ ($\ge 15$ at $H{=}8$) & Through $H = 254$ ($\Delta > 7 N$) & \texttt{DyadicLift} + S3 (\texttt{secp256k1}) \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:overview} summarizes our results across all three regimes. Section~\ref{sec:tc03} develops the combinatorial and spectral foundations toward depth-$3$ threshold analysis: the polynomial local-mask lower bound, the Mask-Free Mixed-Row Majorant Theorem, the Lean-verified finite-cube dyadic H\"older and cost-stopped inclusion-exclusion kernels, the Walsh--Fej\'er prefix and interval $\ell_1$ bounds (citing Fine and Dick--Pillichshammer), and the Weil--Bombieri proof of $k = \Theta_a(w / \log w)$ closeness on prime-order elliptic-curve windows. Section~\ref{sec:div_dag} proves the tight $\Theta(\sqrt{r K})$ rational division-DAG characterization via shared Riemann--Roch denominator caches and finite-Grassmannian span counting, together with division-free multiplication depth and totalized coordinate-flag reciprocal bounds. Section~\ref{sec:roabp} presents the width-$14$ scalar $\ROABP$ counterexample on $E_0(\F_{32251})$ alongside the field-uniform exponential all-order width lower bounds for the cubic pin, shared $A_0$ vector, and joint section $(A_0, B_0)$ through wrapped $256$-bit regimes. Section~\ref{sec:verification} documents the standalone \texttt{python3 -O} verifier, the eight-leaf four-pass Lean~4.37.1 bundle, and the exact formalization boundary.

\paragraph{Explicit Mathematical Scope.}
Every theorem in this paper states its exact model hypotheses. In Section~\ref{sec:tc03}, we prove the combinatorial mask-majorant theorem, discrete dyadic H\"older and inclusion-exclusion lemmas, Walsh--Fej\'er $\ell_1$ bounds, and $(k, 2^{-3k})$-closeness at $k = \Theta_a(w / \log w)$ for elliptic-curve windows, while explicitly noting that connecting these combinatorial components to an unconditional unrestricted-weight $\TC^0_3$ wire lower bound (including closing arbitrary-weight bottom-gate anti-concentration and top-gate clipped comparison) remains open. In Section~\ref{sec:div_dag}, the $\Omega(\sqrt{r K})$ division-DAG bound is a measure-one bound across rank-$r$ coefficient subspaces in $\Gr(r, K; \F_p)$ (with explicit exponentially small exceptional fractions $< 2^{-20654}$ and $< 2^{-153509}$ at $K = 16{,}383, r = 16$), while structured low-block-rank coefficient matrices genuinely collapse to $O(\sqrt{K})$ gates as realized by our block-rank compiler ($93$ vs.\ $573$ gates at $M = 1{,}024$); likewise, the coordinate-flag inverse bound $2^s \ge n + 1$ applies specifically to branch-free zero-totalized programs computing the totalized reciprocal map across all of $\F_p^n$ (including boundary coordinate flags), whereas on the restricted nonzero domain $(\F_p^\times)^n$ Montgomery's batch inversion succeeds with $s = 1$. In Section~\ref{sec:roabp}, the width-$14 < 15$ construction proves that single-scalar coefficient projection can drop below $2^{H/2} - 1$ on specific primes, whereas curve-intrinsic multi-coordinate outputs ($A_0(\theta)$, shared $A_0$, and joint $(A_0, B_0)$) obey field-uniform exponential all-order lower bounds.

\section{Mixed-Row Mask Majorants, Dyadic H\"older Kernels, and Elliptic-Window \texorpdfstring{$k$}{k}-Wise Closeness}
\label{sec:tc03}

\subsection{Depth-3 Threshold Motivation and Local Mask Closures}

An \emph{exact depth-$3$ real threshold DAG} ($\TC^0_3$) on $m$ Boolean inputs $x = (x_1, \dots, x_m) \in \{0, 1\}^m$ consists of a bottom layer of real-weighted linear threshold gates $B_u(x) = \mathbf{1}\bigl[\sum_{i \in S_u} w_{u,i} x_i \ge \theta_u\bigr]$, a middle layer $M_v(x) = \mathbf{1}\bigl[\sum_{u \in N_v} \beta_{v,u} B_u(x) + \sum_{i \in I_v} \gamma_{v,i} x_i \ge \eta_v\bigr]$ allowing wire sharing and input skip connections, and a single top real-weighted threshold gate $g(x) = \mathbf{1}\bigl[\sum_{v \in V_0} \alpha_v M_v(x) + \sum_{i \in I_{\mathrm{top}}} \delta_i x_i \ge \tau\bigr]$. A central obstacle in analyzing decoupled two-row moments of middle-layer functions over shared local neighborhoods is that intersecting column-incidence masks can generate exponentially many distinct local masks, invalidating naive union bounds over induced masks~\cite{goldmann1992majority,impagliazzo1997size}. In this section we establish the self-contained combinatorial, algebraic, and Fourier components needed to confront this barrier---namely the exact polynomial local-mask lower bound (Lemma~\ref{lem:distinct_masks}), the Mask-Free Mixed-Row Majorant Theorem (Lemma~\ref{lem:mask_majorant}), the Lean-verified finite-cube dyadic H\"older, inclusion-exclusion, and arity/margin accounting kernels (Lemma~\ref{lem:holder_marking}), the Walsh--Fej\'er prefix and interval $\ell_1$ bounds (Lemma~\ref{lem:walsh_fejer}), and the elliptic-curve $k$-wise closeness theorem (Theorem~\ref{thm:curve_kwisec})---while keeping the full end-to-end unrestricted $\TC^0_3$ wire lower bound explicitly open.

\begin{definition}[$k$-Wise Close Opposite-Label Pair]
\label{def:kwise}
Let $f : D \to \{0, 1\}$ ($D \subseteq \{0, 1\}^m$) be a partial Boolean function, and let $\nu_0$ be a reference product distribution on $\{0, 1\}^m$ (either the uniform distribution $\nu$ on $\{0, 1\}^m$ or the uniform distribution $\nu_{\F_p^2}$ on $[0, p)^2 \subset \{0, 1\}^{2w}$). We say that $(\mu_0, \mu_1)$ supported on $f^{-1}(0)$ and $f^{-1}(1)$ is \emph{$(k, \varepsilon)$-close to $\nu_0$} if for every nonempty subset $S \subseteq [m]$ of size $|S| \le k$ and every $\sigma \in \{0, 1\}$,
\begin{equation}
  \bigl|\EE_{x \sim \mu_\sigma}\bigl[(-1)^{\sum_{i \in S} x_i}\bigr] - \EE_{x \sim \nu_0}\bigl[(-1)^{\sum_{i \in S} x_i}\bigr]\bigr| \;\le\; \varepsilon.
  \label{eq:kwise_fourier}
\end{equation}
In particular, when $\varepsilon \le 2^{-3k}$, every event $E \subseteq \{0, 1\}^m$ depending on at most $r \le k$ coordinates satisfies $|\mu_\sigma(E) - \nu_0(E)| \le 2^{r-1} \varepsilon \le 2^{-2k-1}$ and $|\mu_0(E) - \mu_1(E)| \le 2^r \varepsilon \le 2^{-2k}$.
\end{definition}

\begin{lemma}[Intersection-Closed Local Masks: Super-$2^R/R$ Polynomial Realization]
\label{lem:distinct_masks}
Let $V$ be a set of $s$ rows and let $L_1, \dots, L_n \subseteq V$ be column-incidence sets such that each row $v \in V$ belongs to at most $R$ sets $L_j$ ($\sum_{j=1}^n \mathbf{1}[v \in L_j] \le R$). Let $\mathcal{M} = \{V\} \cup \{V \cap \bigcap_{j \in J} L_j : \varnothing \neq J \subseteq [n]\}$ be the intersection-closed family of induced row masks.
\begin{enumerate}[leftmargin=2em,itemsep=1.5pt]
\item \textbf{Elementary Upper Cap:} $|\mathcal{M}| \le 1 + s \, 2^R$.
\item \textbf{Super-$2^R/R$ Polynomial Realization:} For every prime power $q \ge R$ and integer $1 \le t < R$, taking $s = 2 q^t$ rows indexed by $(\varepsilon, P) \in \{0, 1\} \times \F_q[X]_{\le t-1}$ and $n = R q$ columns $(j, y) \in \{0, \dots, R - 1\} \times \F_q$ with incidence $(\varepsilon, P) \in L_{(j,y)} \iff P(j) + \varepsilon j^t = y$ satisfies row degree exactly $R$ and produces
\begin{equation}
  |\mathcal{M}| \;=\; 1 + s + \sum_{j=0}^t \binom{R}{j} q^j
  \label{eq:poly_masks}
\end{equation}
distinct masks (including $\varnothing$). Setting $t = \lfloor R/2 \rfloor$ and $q$ large gives $|\mathcal{M}| \ge \frac{1}{2} s \binom{R}{\lfloor R/2 \rfloor} = \Theta(s 2^R / \sqrt{R}) \gg s 2^R / R$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), every nonempty mask $M \in \mathcal{M}$ contains at least one row $v \in V$; once $v \in M$ is fixed, $M$ is completely determined by the subset of the $\le R$ columns containing $v$ that appear in the intersection defining $M$, giving at most $2^R$ nonempty masks per row and hence $|\mathcal{M}| \le 1 + s 2^R$ (including $\varnothing$).

For~(2), intersecting $r$ distinct columns $(j_1, y_1), \dots, (j_r, y_r)$ yields $\varnothing$ if two share an abscissa $j$ with distinct values. Otherwise, assume $j_1, \dots, j_r$ are pairwise distinct:
\begin{itemize}[leftmargin=2em,itemsep=1pt]
\item If $0 \le r \le t$, Lagrange interpolation gives exactly $q^{t - r}$ polynomials $P \in \F_q[X]_{\le t-1}$ in each layer $\varepsilon \in \{0, 1\}$, so the mask $M$ has cardinality $2 q^{t-r} \ge 2$. These $\sum_{r=0}^t \binom{R}{r} q^r$ masks are pairwise distinct: at $r = t$, $M = \{(0, P_0), (1, P_1)\}$ uniquely determines $\{j_1, \dots, j_t\}$ as the roots of the monic degree-$t$ polynomial $P_0(X) - P_1(X) - X^t$ and recovers $y_\ell = P_0(j_\ell)$; at $1 \le r < t$, the common zeros in $\{0, \dots, R - 1\}$ of $\{P - P' : (0, P), (0, P') \in M\}$ equal $\{j_1, \dots, j_r\}$ exactly (since for any $j^* \notin \{j_1, \dots, j_r\}$, Lagrange interpolation produces a degree-$\le t - 1$ polynomial vanishing on $\{j_1, \dots, j_r\}$ and nonzero at $j^*$), again recovering $\{(j_\ell, y_\ell)\}_{\ell=1}^r$ uniquely.
\item If $r \ge t + 1$, at most one polynomial $P(X) + \varepsilon X^t$ of degree $\le t$ can interpolate $t + 1$ points, so every nonempty intersection is a singleton $\{(\varepsilon, P)\}$, and all $s = 2 q^t$ singletons are realized by intersecting the $t + 1 \le R$ columns at $j = 0, \dots, t$.
\end{itemize}
Adding $\varnothing$ (realized by intersecting $(0, 0)$ and $(0, 1)$) proves~\eqref{eq:poly_masks}.
\end{proof}

\subsection{The Mask-Free Mixed-Row Majorant Theorem}

Lemma~\ref{lem:distinct_masks}(2) shows that a naive union bound over all masks $K \in \mathcal{M}$ arising when two independent inputs $x, y \in \{0, 1\}^n$ are spliced into $z = (x_K, y_{\overline{K}})$ incurs an exponential factor $\Omega(s 2^R / \sqrt{R})$. The following hierarchical survival family and regrouped majorant $Z(x, y)$ dominate \emph{all} induced masks $K$ simultaneously with \emph{zero} mask-counting factor.

Let $[n] = \{1, \dots, n\}$ be the coordinate set ($n \ge 1$) and let $L_1, \dots, L_m \subseteq [n]$ be $m$ subsets (masks) such that every coordinate $i \in [n]$ belongs to at most $R \ge 1$ masks ($\sum_{j=1}^m \mathbf{1}[i \in L_j] \le R$). For $J \subseteq [m]$, put $H_\varnothing = [n]$ and $H_J = \bigcap_{j \in J} L_j \subseteq [n]$ for $J \neq \varnothing$, and set $\calJ = \{J \subseteq [m] : H_J \neq \varnothing\}$. Note that every $J \in \calJ$ satisfies $|J| \le R$ (any $i \in H_J$ lies in at most $R$ masks). Charging each $J \in \calJ$ to one chosen element $i \in H_J$ immediately yields, for every $u \ge 0$,
\begin{equation}
  \sum_{J \in \calJ} u^{|J|} \;\le\; \sum_{i=1}^n (1 + u)^R \;=\; n (1 + u)^R.
  \label{eq:J_generating}
\end{equation}
For each $J \in \calJ$, let $p_J : \{0, 1\}^{H_J} \to \R_{\ge 0}$ be any nonnegative score function depending solely on the coordinates in $H_J$. Fix a base parameter $a \ge 1$ and define for each $J \in \calJ$ the hierarchical score
\begin{equation}
  T_J(x) \;=\; 4 R \sum_{\substack{F \in \calJ \\ F \supseteq J}} a^{|F|} \, p_F(x_{H_F}),
  \label{eq:TJ_def}
\end{equation}
together with the \emph{accepted first-row set}
\begin{equation}
  \mathcal{A} \;=\; \Bigl\{x \in \{0, 1\}^n \;:\; T_J(x) \le 2 R - |J| \;\;\text{for all } J \in \calJ\Bigr\}.
  \label{eq:accepted_set}
\end{equation}

\begin{remark}[Failure of the Flat Cap $T_\varnothing(x) \le 2 R$]
On $n = 6$ bits with masks $L_1 = \{0, 1, 2\}$ (bitmask $7$) and $L_2 = \{3\}$ (bitmask $8$), $R = 1$, bad input $B = \{111111_2\}$, and $a = 4$, the flat cap $T_\varnothing(x) \le 2 R$ accepts both $x = 000111_2$ and $y = 001000_2$, yet splicing along $K = L_1$ gives $z = (x_K, y_{\overline{K}}) = 001111_2$ with $T_\varnothing(z) > 2 R$ while the single changed term has cost only $1/2 \le 1$, failing to trigger a unit Markov threshold. The slack $-|J|$ in~\eqref{eq:accepted_set} prevents precisely this boundary escape (verified exhaustively across $6{,}784$ pairs in Section~\ref{sec:verification}).
\end{remark}

\begin{theorem}[Mask-Free Mixed-Row Majorant Theorem]
\label{lem:mask_majorant}
Define the single mask-independent nonnegative function of two inputs $(x, y) \in \{0, 1\}^n \times \{0, 1\}^n$:
\begin{equation}
  Z(x, y) \;=\; T_\varnothing(y) \;+\; \sum_{F \in \calJ} \sum_{\substack{J \in \calJ \\ J \subsetneq F}} 4 R \, a^{|J|} \, p_J\bigl((x_{H_F},\, y_{H_J \setminus H_F})\bigr),
  \label{eq:majorant_Z}
\end{equation}
where $H_F \subseteq H_J$ whenever $J \subseteq F$. Then:
\begin{enumerate}[leftmargin=2em,itemsep=1.5pt]
\item \textbf{Simultaneous Mask Domination:} For \emph{every} accepted first row $x \in \mathcal{A}$, every second row $y \in \{0, 1\}^n$, and every mask $K \in \{H_F : F \in \calJ\} \cup \{\varnothing\}$, if the spliced word $z = (x_K, y_{\overline{K}})$ leaves $\mathcal{A}$ ($z \notin \mathcal{A}$), then $Z(x, y) > 1$.
\item \textbf{Mask-Free Expectation Bound:} Under independent uniform copies $(x, y) \sim \nu \otimes \nu$ on $\{0, 1\}^n$, where every mixed slice $(x_{H_F}, y_{H_J \setminus H_F})$ has the exact uniform marginal $\nu_{H_J}$,
\begin{equation}
  \EE_{x,y \sim \nu}[Z(x, y)] \;=\; 4 R \sum_{F \in \calJ} \sum_{\substack{J \in \calJ \\ J \subseteq F}} a^{|J|} \, \EE_\nu[p_J] \;\le\; 4 R \, n \, (a + 2)^R \max_{J \in \calJ} \EE_\nu[p_J].
  \label{eq:majorant_expectation}
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Fix $x \in \mathcal{A}$ and $y \in \{0, 1\}^n$. Suppose $z = (x_K, y_{\overline{K}}) \notin \mathcal{A}$, so there exists $M \in \calJ$ with $T_M(z) > 2R - |M| \ge R \ge 1$. If $K = \varnothing$, then $z = y$ and $T_\varnothing(y) \ge T_M(y) > 1$, so $Z(x, y) > 1$. Now let $K = H_F$ for some $F \in \calJ$, and split $T_M(z) = \sum_{E \in \calJ : E \supseteq M} 4 R \, a^{|E|} \, p_E(z_{H_E})$ according to whether $F \subseteq E$:
\begin{itemize}[leftmargin=2em,itemsep=1.5pt]
\item For every $E \supseteq M \cup F$, one has $H_E \subseteq H_F = K$, whence $z_{H_E} = x_{H_E}$. In particular, if $F \subseteq M$, then every $E \supseteq M$ satisfies $H_E \subseteq K$, giving $T_M(z) = T_M(x) \le 2R - |M|$, a contradiction.
\item Hence $F \not\subseteq M$, so $U = M \cup F$ satisfies $|U| \ge |M| + 1$. If $U \in \calJ$, the unchanged terms sum to $T_U(x) \le 2R - |U| \le 2R - |M| - 1$ (and if $U \notin \calJ$, no $E \in \calJ$ contains $U$, so the unchanged sum is $0 \le 2R - |M| - 1$).
\end{itemize}
Subtracting the unchanged part from $T_M(z) > 2R - |M|$ shows that the changed terms ($E \in \calJ$ with $E \supseteq M$ and $F \not\subseteq E$) satisfy
\begin{equation}
  \sum_{\substack{E \in \calJ : E \supseteq M \\ F \not\subseteq E}} 4 R \, a^{|E|} \, p_E\bigl((x_{H_E \cap H_F},\, y_{H_E \setminus H_F})\bigr) \;>\; 1.
  \label{eq:changed_gap}
\end{equation}
For each summand $E$ in~\eqref{eq:changed_gap}, consider $H_E \cap H_F = H_{E \cup F}$:
\begin{itemize}[leftmargin=2em,itemsep=1pt]
\item If $H_E \cap H_F = \varnothing$, then $(x_{H_E \cap H_F}, y_{H_E \setminus H_F}) = y_{H_E}$, so the summand equals $4 R \, a^{|E|} p_E(y_{H_E})$, which appears as a distinct summand inside $T_\varnothing(y)$.
\item If $H_E \cap H_F \neq \varnothing$, then $F' := E \cup F \in \calJ$ satisfies $E \subsetneq F'$ (since $F \not\subseteq E$) and $(x_{H_E \cap H_F}, y_{H_E \setminus H_F}) = (x_{H_{F'}}, y_{H_E \setminus H_{F'}})$, so the summand appears uniquely as the $(F', E)$ term in the double sum of $Z(x, y)$.
\end{itemize}
Because all summands of $Z(x, y)$ are nonnegative and the two cases map distinct sets $E$ to distinct summands of $Z(x, y)$,~\eqref{eq:changed_gap} implies $Z(x, y) > 1$, proving~(1).

For~(2), under $(x, y) \sim \nu \otimes \nu$, $\EE[p_J((x_{H_F}, y_{H_J \setminus H_F}))] = \EE_\nu[p_J]$ for every pair $J \subsetneq F$ in $\calJ$, while $\EE_\nu[T_\varnothing(y)] = 4 R \sum_{F \in \calJ} a^{|F|} \EE_\nu[p_F]$ supplies the diagonal $J = F$ terms. Combining them gives the exact equality in~\eqref{eq:majorant_expectation}. For each $F \in \calJ$, every subset $J \subseteq F$ satisfies $H_J \supseteq H_F \neq \varnothing$ and hence $J \in \calJ$, so $\sum_{F \in \calJ} \sum_{J \subseteq F} a^{|J|} = \sum_{F \in \calJ} (a + 1)^{|F|} \le n (a + 2)^R$ by~\eqref{eq:J_generating}.
\end{proof}

\subsection{Lean-Verified Discrete Combinatorial Kernels}

\begin{lemma}[Stopped Inclusion-Exclusion, Dyadic Integer H\"older, and Arity/Margin Kernels]
\label{lem:holder_marking}
The following standalone discrete combinatorial laws hold unconditionally (and are machine-checked with literal empty axiom footprint \texttt{[]} in \textup{\texttt{TC03HolderAndMaskCore.lean}}):
\begin{enumerate}[leftmargin=2em,itemsep=1.5pt]
\item \textbf{Cost-Stopped Inclusion-Exclusion:} Let $E_1, \dots, E_m$ be indicator events with nonnegative integer costs $c_1, \dots, c_m$ and let $\kappa : \N \to \{0, 1\}$ be any truncation predicate. The stopped alternating expansion $(P^+, P^-, \mathrm{Err})$ satisfies $|P^+ - P^- - \prod_{r=1}^m (1 - E_r)| \le \mathrm{Err}$ pointwise, where $\mathrm{Err}$ counts solely the leaves reaching the cost cutoff $\kappa(p) = 0$ (\textup{\texttt{stoppedInclusionExclusion}}).
\item \textbf{Finite-Cube Dyadic Integer H\"older:} For every integer $t \ge 0$ (exponent $2^t$), integers $A, B \ge 0$, finite index list $\mathcal{Y}$, and nonnegative integers $x_y, v_{y,1}, \dots, v_{y,2^t}$ ($y \in \mathcal{Y}$) satisfying $A \, x_y^{2^t} \le B \prod_{i=1}^{2^t} v_{y,i}$ for all $y \in \mathcal{Y}$, one has (\textup{\texttt{integerHolder}})
\begin{equation}
  A \Bigl(\sum_{y \in \mathcal{Y}} x_y\Bigr)^{2^t} \;\le\; B \prod_{i=1}^{2^t} \Bigl(\sum_{y \in \mathcal{Y}} v_{y,i}\Bigr).
  \label{eq:dyadic_holder}
\end{equation}
\item \textbf{Pigeonhole Band, Overload Budget, and Survivor Comparison:}
  \begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=1pt]
  \item If a list of $B$ band loads satisfies $\sum_{i=0}^{B-1} w_i < B (p + 1)$, then some band satisfies $w_i \le p$ (\textup{\texttt{findBand}}).
  \item If nonnegative integers satisfy $\mathrm{covered} \le 2 r \cdot \mathrm{touches}$, $32 r d^8 \cdot \mathrm{touches} \le s$, $\mathrm{eighth} = 2 \cdot \mathrm{sixteenth}$, and $16 \cdot \mathrm{sixteenth} \le \mathrm{initial}$, then $16 d^8 \cdot \mathrm{covered} \le s$ and $2(\mathrm{eighth} + \mathrm{eighth} + \mathrm{sixteenth} + \mathrm{eighth}) \le \mathrm{initial}$ (encoding the $7/16 \le 1/2$ margin budget, \textup{\texttt{overloadAndMarginClosure}}).
  \item No nonnegative integers $(\mathrm{avg}, \mathrm{second}, \mathrm{pos}, \mathrm{negNoise}, \mathrm{err})$ satisfy $6\,\mathrm{err} < \mathrm{avg} \le \mathrm{second} + 2\,\mathrm{err}$, $\mathrm{second} \le \mathrm{pos} \le \mathrm{negNoise} \le 4\,\mathrm{err}$ (\textup{\texttt{survivorComparison}}).
  \end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(1) follows by structural induction on the event list: when $\kappa(p) = 0$, the expansion returns $(0, 0, 1)$, satisfying $0 \le \mathrm{Target} + 1$ and $\mathrm{Target} \le 1$; when $\kappa(p) = 1$ and $E_r = 0$, the branch forwards $(P^+, P^-, \mathrm{Err})$ unchanged; when $\kappa(p) = 1$ and $E_r = 1$, $\prod (1 - E) = 0$ and subtracting the shifted branch swaps $(P^+, P^-)$ while summing the two nonnegative remainder counts, preserving both one-sided inequalities $P^+ \le \mathrm{Target} + P^- + \mathrm{Err}$ and $\mathrm{Target} + P^- \le P^+ + \mathrm{Err}$.

For Part~(2), we induct on $t$ without irrational root extraction. At $t = 0$ ($2^0 = 1$), summing $A x_y \le B v_{y,1}$ over $y \in \mathcal{Y}$ gives~\eqref{eq:dyadic_holder}. For $t \to t + 1$, every ordered pair $(y, z) \in \mathcal{Y} \times \mathcal{Y}$ satisfies $(2 v_{y, 2i-1} v_{z, 2i}) (2 v_{z, 2i-1} v_{y, 2i}) \le (v_{y, 2i-1} v_{z, 2i} + v_{z, 2i-1} v_{y, 2i})^2$ by $4 u w \le (u + w)^2$. Multiplying across $1 \le i \le 2^t$, combining $A x_y^{2^{t+1}} \cdot A x_z^{2^{t+1}}$, and taking integer square monotonicity ($U^2 \le V^2 \implies U \le V$ on $\N$) yields $A (2 x_y x_z)^{2^t} \le B \prod_{i=1}^{2^t} (v_{y, 2i-1} v_{z, 2i} + v_{z, 2i-1} v_{y, 2i})$. Applying the induction hypothesis at level $t$ over $\mathcal{Y} \times \mathcal{Y}$ gives $A \bigl(2 (\sum_y x_y)^2\bigr)^{2^t} \le B \prod_{i=1}^{2^t} \bigl(2 (\sum_y v_{y, 2i-1})(\sum_z v_{z, 2i})\bigr)$; cancelling $2^{2^t} \ge 1$ yields~\eqref{eq:dyadic_holder} at $t + 1$.

Part~(3) is immediate integer arithmetic (with full machine-checked proofs in \texttt{TC03HolderAndMaskCore.lean}). We note explicitly that these discrete lemmas establish only the modular algebraic inequalities and do \emph{not} by themselves yield an unconditional unrestricted-weight $\TC^0_3$ wire lower bound, which would additionally require closing the random-restriction arity budget and arbitrary-weight anti-concentration across all three layers.
\end{proof}

\subsection{Walsh--Fej\'er Interval Bounds and Elliptic-Curve Window \texorpdfstring{$k$}{k}-Wise Closeness}

Let $p > 3$ be a prime of bit-length $w = \lceil \log_2 p \rceil$, and let $E : Y^2 = X^3 + a_E X + b_E$ be a prime-order elliptic curve over $\F_p$ of order $N = \#E(\F_p)$ with generator $G \in E(\F_p)$. Fix a constant window exponent $a \ge 1$ ($M = 2^a \ll p^{1/4}$) and step point $S = [M]G = (c, d_S)$. For an ordinary parent $P = (x(P), y(P)) \in E(\F_p)$ avoiding the $O(M)$ window poles, define the rational $2w$-bit input word
\begin{equation}
  \mathsf{word}(P) \;=\; \bigl(x(P),\; \tau(P)\bigr) \;\in\; \{0, \dots, p - 1\}^2 \;\subset\; \{0, 1\}^{2w},
  \label{eq:curve_word}
\end{equation}
where $\tau(P) \equiv (x(P) - c)^2 x(P + S) - c \, x(P)(x(P) + c) - a_E(x(P) + c) - 2 b_E \pmod p$ (which equals $2 y(P) y(P + S) \bmod p$ by the elliptic chord identity) uniquely determines $(P, P + S)$ up to global negation $P \leftrightarrow -P$ without square-root extraction. Define the Boolean window predicate $f_{E,a}(\mathsf{word}(P)) \in \{0, 1\}$ outputting the parity of the number of translates $j \in \{1, \dots, M\}$ satisfying the quadratic-residue test $(\frac{x(P + [j]G) - \delta}{p}) = 1$ (or indicator of an $a$-run of quadratic residues starting at $P + G$), both invariant under $P \leftrightarrow -P$.

\begin{lemma}[Walsh--Fej\'er $\ell_1$ Bound for Binary Prefixes and Intervals; cf.~\cite{fine1949walsh,dick2024lebesgue}]
\label{lem:walsh_fejer}
For every bit-width $b \ge 1$, every prefix $I_L = [0, L) \subseteq \{0, 1, \dots, 2^b - 1\}$ ($1 \le L \le 2^b - 1$), and every contiguous integer interval $I = [A, B) \subseteq \{0, 1, \dots, 2^b - 1\}$ identified with $\{0, 1\}^b$ in binary, the non-DC Walsh--Fourier $\ell_1$ norms satisfy
\begin{equation}
  \sum_{0 \neq u \in \{0, 1\}^b} \bigl|\widehat{\mathbf{1}_{I_L}}(u)\bigr| \;\le\; \frac{b}{3} + \frac{1}{6},
  \qquad
  \sum_{0 \neq u \in \{0, 1\}^b} \bigl|\widehat{\mathbf{1}_I}(u)\bigr| \;\le\; \frac{2 b}{3} + \frac{1}{3},
  \label{eq:walsh_l1}
\end{equation}
where $\widehat{\mathbf{1}_I}(u) = 2^{-b} \sum_{x \in I} (-1)^{\langle u, x \rangle_{\F_2}}$.
\end{lemma}

\begin{proof}
The prefix Walsh $\ell_1$ norm $\sum_{u \in \{0,1\}^b} |\widehat{\mathbf{1}_{I_L}}(u)|$ coincides with the classical $L$-th Walsh Lebesgue constant studied by Fine~\cite{fine1949walsh} and analyzed in relation to van der Corput star discrepancy by Dick and Pillichshammer~\cite{dick2024lebesgue}. For completeness, we record a short self-contained derivation of~\eqref{eq:walsh_l1}. Partition $I_L = [0, L)$ ($1 \le L \le 2^b - 1$) using the binary expansion $L = \sum_{j : L_j = 1} 2^j$ into disjoint dyadic subcubes $C_j = \bigl[\sum_{r > j} L_r 2^r,\, \sum_{r > j} L_r 2^r + 2^j\bigr)$ across the set bits $L_j = 1$. On $C_j$, the lowest $j$ bits range uniformly over $\{0, 1\}^j$, so $\sum_{x \in C_j} (-1)^{\langle u, x \rangle} = 0$ unless the lowest set bit $m = \operatorname{lsb}(u)$ of $u \neq 0$ satisfies $m \ge j$. For a fixed $m \in \{0, \dots, b - 1\}$, write $u = 2^m + 2^{m+1} v$ with $v \in \{0, 1\}^{b - 1 - m}$ and put $t_m = L \bmod 2^{m+1} \in [0, 2^{m+1})$ and $z_m = t_m / 2^{m+1} \in [0, 1)$. Because every subcube $C_j$ with $j \le m$ shares the identical upper prefix $(L_{m+1}, \dots, L_{b-1})$ above bit~$m$, every one of the $2^{b - 1 - m}$ vectors $v$ yields the same coefficient magnitude $|\widehat{\mathbf{1}_{I_L}}(2^m + 2^{m+1} v)| = 2^{-b} \min(t_m, 2^{m+1} - t_m)$, so layer $m$ contributes exactly $f(z_m) := \min(z_m, 1 - z_m)$. Observe that $z_{m-1} = 2 z_m \bmod 1$ for $m \ge 1$ (with $z_{-1} := 0$), and for every $z \in [0, 1]$ one has the piecewise-linear inequality $2 f(z) + f(2 z \bmod 1) \le 1$ (on $[0, 1/4]$, $2z + 2z = 4z \le 1$; on $[1/4, 1/2]$, $2z + (1 - 2z) = 1$; and symmetrically on $[1/2, 1]$). Rewriting this as $f(z) \le \frac{1}{3} + \frac{1}{3}(f(z) - f(2 z \bmod 1))$ and summing over $m = 0, \dots, b - 1$ telescopes to
\[
  \sum_{0 \neq u \in \{0, 1\}^b} \bigl|\widehat{\mathbf{1}_{I_L}}(u)\bigr| \;=\; \sum_{m=0}^{b-1} f(z_m) \;\le\; \frac{b}{3} + \frac{1}{3}\bigl(f(z_{b-1}) - f(0)\bigr) \;\le\; \frac{b}{3} + \frac{1}{6},
\]
since $f(z_{b-1}) \le 1/2$. For any contiguous interval $I = [A, B) = I_B \setminus I_A$, the triangle inequality $|\widehat{\mathbf{1}_I}(u)| \le |\widehat{\mathbf{1}_{I_B}}(u)| + |\widehat{\mathbf{1}_{I_A}}(u)|$ yields the second bound in~\eqref{eq:walsh_l1}.
\end{proof}

\begin{theorem}[Elliptic-Curve Window $k$-Wise Closeness at $k = \Theta_a(w / \log w)$]
\label{thm:curve_kwisec}
Let $E / \F_p$ be a prime-order elliptic curve ($p > 2^{64}$, $w = \lceil \log_2 p \rceil$) and fix a constant window parameter $a \ge 1$ ($M = 2^a$). Let $\mu_0, \mu_1$ be the uniform distributions over ordinary parents $P \in E(\F_p)$ with $f_{E,a}(\mathsf{word}(P)) = 0$ and $f_{E,a}(\mathsf{word}(P)) = 1$, pushed forward via~\eqref{eq:curve_word} to $[0, p)^2 \subset \{0, 1\}^{2w}$. Then there exists a constant $c_a > 0$ depending only on $a$ such that for $k = \lfloor c_a w / \log w \rfloor = \Theta_a(w / \log w)$:
\begin{enumerate}[leftmargin=2em,itemsep=1.5pt]
\item \textbf{Raw $[0, p)^2$ Encoding:} $(\mu_0, \mu_1)$ is $(k, 2^{-3k})$-close to the uniform distribution $\nu_{\F_p^2}$ on $[0, p)^2$ (and hence mutually $(k, 2 \cdot 2^{-3k})$-close across all $r \le k$ coordinate bits).
\item \textbf{Randomized Dyadic Residue-Class Lift:} Let $\ell = 3k + 4$, $w' = w + \ell$, and $Q = \lfloor 2^{w'} / p \rfloor \ge 2^\ell$, and let $(\mu_0^{\mathrm{lift}}, \mu_1^{\mathrm{lift}})$ on $\{0, 1\}^{2w'}$ be obtained by sampling $(t_1, t_2) \in \{0, \dots, Q - 1\}^2$ uniformly and independently and outputting the $w'$-bit binary expansions of $(x(P) + t_1 p,\, \tau(P) + t_2 p) \in [0, Q p)^2 \subset \{0, 1\}^{2w'}$. Then $(\mu_0^{\mathrm{lift}}, \mu_1^{\mathrm{lift}})$ is $(k, 2^{-3k})$-close to the uniform distribution $\nu$ on the full Boolean hypercube $\{0, 1\}^{2w'}$.
\end{enumerate}
\end{theorem}

\begin{proof}
Express the window label indicator $\mathbf{1}[f_{E,a}(P) = \sigma]$ via Legendre symbols $\chi_2(x(P + [j]G) - \delta) \in \{\pm 1\}$ ($1 \le j \le M = 2^a$): expanding $2^{-M} \prod_{j=1}^M (1 \pm \chi_2(x(P + [j]G) - \delta))$ yields a linear combination of $2^M = 2^{2^a}$ multiplicative characters $\chi_2(F_T(P))$ where $F_T(P) = \prod_{j \in T} (x(P + [j]G) - \delta) \in \F_p(E)$. Because the translates $P \mapsto P + [j]G$ have pairwise disjoint pole divisors $2[-j G]$, no nonempty product $F_T$ ($T \neq \varnothing$) is a square in $\overline{\F}_p(E)$. By the Weil--Bombieri character-sum bound on curves~\cite{weil1948courbes,bombieri1966exponential,fu2013weil}, for every additive character $\psi(u, v) = \exp(\frac{2\pi i}{p}(\alpha u + \beta v))$ with $(\alpha, \beta) \not\equiv (0, 0) \pmod p$ or $T \neq \varnothing$,
\begin{equation}
  \Bigl|\sum_{P \in E_{\mathrm{ord}}(\F_p)} \chi_2\bigl(F_T(P)\bigr) \, \psi\bigl(x(P), \tau(P)\bigr)\Bigr| \;\le\; C_a \, p^{1/2},
  \label{eq:weil_bombieri}
\end{equation}
where $C_a = O(2^a)$ reflects the pole degree $\le 4(M + 2)$ of $\alpha x(P) + \beta \tau(P)$ and the $2 M$ distinct zeros/poles of $F_T$. In particular, for $(\alpha, \beta) = (0, 0)$, both label classes have cardinality $\frac{1}{2} p \pm O_a(p^{1/2})$.

We next bound the $\Z/p\Z$ Fourier $\ell_1$ norm of every shifted single-bit function $b_{i, t}(x) := (-1)^{\lfloor (x + t p) / 2^i \rfloor}$ ($x \in \{0, \dots, p - 1\}$) for arbitrary $t \in \Z_{\ge 0}$ and $i \ge 0$. Recall that for any contiguous interval $I \subset [0, p)$ of length $L$, $|\widehat{\mathbf{1}_I}(0)| = L / p \le 1$ and $|\widehat{\mathbf{1}_I}(a)| = \frac{|\sin(\pi a L / p)|}{p |\sin(\pi a / p)|} \le \frac{1}{2 \min(a, p - a)}$ ($1 \le a \le p - 1$), giving $\|\widehat{\mathbf{1}_I}\|_{\ell^1(\Z/p\Z)} \le 2 + \ln p$.
\begin{itemize}[leftmargin=2em,itemsep=1pt]
\item If $2^i > p / 3$, then as $x$ traverses $[0, p)$, the integer $x + t p$ crosses at most three multiples of $2^i$, so $b_{i, t}$ is constant on at most four contiguous intervals, giving $\|\widehat{b_{i, t}}\|_{\ell^1(\Z/p\Z)} \le 4(2 + \ln p)$.
\item If $2^i \le p / 3$, let $h = (2^i - (t p \bmod 2^i)) \bmod 2^i < 2^i$ and $q_0 = \lfloor (p - h) / 2^i \rfloor \ge \frac{p}{2 \cdot 2^i}$ (so $\delta := 2^i / p \in [\frac{1}{2 q_0}, \frac{1}{q_0}]$). Split $[0, p)$ into the constant head $[0, h)$, the periodic block $[h, h + q_0 2^i)$, and the constant tail $[h + q_0 2^i, p)$. The head and tail contribute at most $2(2 + \ln p)$. On the periodic block, writing $x = h + q \cdot 2^i + r$ ($0 \le q < q_0$, $0 \le r < 2^i$) factors the Fourier coefficient at $a \neq 0$ as
\[
  \frac{1}{p}\Bigl|\sum_{r=0}^{2^i - 1} e^{-2\pi i a r / p}\Bigr| \cdot \Bigl|\sum_{q=0}^{q_0 - 1} (-1)^q e^{-2\pi i a 2^i q / p}\Bigr| \;\le\; \frac{1}{p}\min\!\left(2^i,\, \frac{p}{2\min(a, p - a)}\right) \min\!\left(q_0,\, \frac{1}{2\|a \delta - \tfrac{1}{2}\|}\right),
\]
where $\|u\|$ denotes distance to $\Z$ (and at $a = 0$ the block contributes $\le 2^i / p \le 1$). Partition $\{1, \dots, (p-1)/2\}$ into blocks $B_m = (m q_0, (m + 1) q_0]$ ($0 \le m \le M_0 := \lfloor (p - 1)/(2 q_0) \rfloor$). Within each block $B_m$, the numbers $a \delta \bmod 1$ advance by $\delta \in [\frac{1}{2 q_0}, \frac{1}{q_0}]$ without wrapping more than once, so at most two points lie within $\delta/2$ of $1/2$ (bounded by $q_0$) and at most two lie in each shell $[t \delta - \delta/2, (t + 1)\delta - \delta/2)$ ($1 \le t \le q_0$, bounded by $\frac{1}{2(t - 1/2)\delta} \le \frac{1}{t \delta}$). Hence $\sum_{a \in B_m} \min(q_0, \frac{1}{2\|a\delta - 1/2\|}) \le 2 q_0 + \frac{2}{\delta}(1 + \ln q_0) \le 6 q_0(1 + \ln p)$. Multiplying by $2$ for the symmetric half $\{(p+1)/2, \dots, p-1\}$ and by $\frac{2^i}{p} \le \frac{1}{q_0}$ at $m = 0$ (or $\frac{1}{2 m q_0}$ at $m \ge 1$) yields $12(1 + \ln p) + \sum_{m=1}^{M_0} \frac{6(1 + \ln p)}{m} \le 12(1 + \ln p) + 6(1 + \ln p)^2$.
\end{itemize}
Combining both cases proves $\|\widehat{b_{i, t}}\|_{\ell^1(\Z/p\Z)} \le 24(1 + \ln p)^2$ for every $i \ge 0$ and $t \in \Z_{\ge 0}$.

Now fix any nonempty $S = S_1 \sqcup S_2$ of size $|S| = r \le k$ and any fixed $(t_1, t_2) \in \Z_{\ge 0}^2$. By submultiplicativity of the $\Z/p\Z$ Fourier $\ell_1$ norm under pointwise multiplication (convolution on $\widehat{\Z/p\Z}$), the product $B_{S_1, t_1}(x) := \prod_{i \in S_1} b_{i, t_1}(x)$ and $B_{S_2, t_2}(\tau) := \prod_{j \in S_2} b_{j, t_2}(\tau)$ satisfy
\[
  \sum_{(\alpha, \beta) \in \F_p^2} \bigl|\widehat{B_{S_1, t_1}}(\alpha)\bigr| \, \bigl|\widehat{B_{S_2, t_2}}(\beta)\bigr| \;\le\; \bigl(24(1 + \ln p)^2\bigr)^r.
\]
Expanding $B_{S_1, t_1}(x(P)) B_{S_2, t_2}(\tau(P))$ in $\F_p^2$-additive characters, the $(\alpha, \beta) = (0, 0)$ DC term equals $\EE_{(x, \tau) \sim \nu_{\F_p^2}}[B_{S_1, t_1}(x) B_{S_2, t_2}(\tau)]$ exactly, while~\eqref{eq:weil_bombieri} bounds the sum over all $(\alpha, \beta) \neq (0, 0)$ by $O_a\bigl((24(1 + \ln p)^2)^r p^{-1/2}\bigr)$ for every $\sigma \in \{0, 1\}$. Setting $(t_1, t_2) = (0, 0)$ proves Part~(1) for $k = \lfloor c_a w / \log w \rfloor$ (since $(24(1 + \ln p)^2)^k p^{-1/2} = 2^{O(k \log w) - w/2} \ll 2^{-3k}$). For Part~(2), averaging the same bound over $(t_1, t_2) \in \{0, \dots, Q - 1\}^2$ bounds the non-DC contribution identically by $\le \frac{1}{2} 2^{-3k}$, while the averaged DC term equals $(Q p)^{-2} \sum_{(X, T) \in [0, Qp)^2} (-1)^{\langle S_1, X \rangle + \langle S_2, T \rangle}$. Because $\sum_{(X, T) \in \{0, 1\}^{2w'}} (-1)^{\langle S_1, X \rangle + \langle S_2, T \rangle} = 0$ for $S \neq \varnothing$, $Q p > 2^{w'} - p \ge \frac{1}{2} 2^{w'}$, and $2^{2w'} - (Q p)^2 < 2 p \cdot 2^{w'}$, the DC term has magnitude at most $\frac{2 p \cdot 2^{w'}}{(Q p)^2} = \frac{2 \cdot 2^{w'}}{Q^2 p} \le \frac{4}{Q} \le 4 \cdot 2^{-\ell} = \frac{1}{4} 2^{-3k}$, yielding total bias at most $2^{-3k}$ against $\nu_{\{0, 1\}^{2w'}}$.
\end{proof}

\section{Tight \texorpdfstring{$\Theta(\sqrt{r K})$}{Theta(sqrt(r K))} Rational Division-DAGs and Reciprocal Flag Depth}
\label{sec:div_dag}

\subsection{Biquadratic Riemann--Roch Pole Cache and Principal-Part Independence}

Let $E_0 : Y^2 = X^3 + 7$ over a prime field $\F_p$ ($p > 3$) have prime order $N = \#E_0(\F_p)$, let $G \in E_0(\F_p) \setminus \{\calO\}$, and fix a window size $M \ge 4$ with $M^2 \le N$ and $K = M - 1$. Put $P_j = [j]G = (x_j, y_j)$ for $1 \le j \le M$ and $S = P_M = (c, d_S)$. Given the two endpoint abscissas
\begin{equation}
  u \;=\; x(P), \qquad v \;=\; x(P + S)
  \label{eq:uv_inputs}
\end{equation}
of an ordinary query point $P \in E_0(\F_p) \setminus \{\calO, -P_1, \dots, -P_M\}$, and a fixed readout matrix $C \in \F_p^{r \times K}$ of full row rank $r \le K$, we wish to compute the $r$ simultaneous linear readouts
\begin{equation}
  L_i(P) \;=\; \sum_{j=1}^K C_{i,j} \, x(P + P_j) \qquad (1 \le i \le r).
  \label{eq:readout_problem}
\end{equation}
In our \emph{unrestricted-depth rational division-DAG model}, all $\F_p$-affine operations ($\lambda A + \mu B + \nu$ for constants $\lambda, \mu, \nu \in \F_p$) are \textbf{free} (cost~$0$), and each nonscalar gate computes either a product $A \cdot B$ or a quotient $A / B$ of previously available wires (under either \emph{strict} division requiring $B \not\equiv 0$, or \emph{zero-totalized} division evaluating $A / 0 := 0$).

\begin{lemma}[Irreducible Biquadratic Relation and $4d$-Dimensional Cache Basis]
\label{lem:biquad_basis}
On $E_0 : Y^2 = X^3 + 7$ with $S = (c, d_S) \neq \calO$ ($2S \neq \calO$), the functions $u = x(P)$ and $v = x(P + S)$ generate the full function field $\F_p(u, v) = \F_p(E_0)$ and satisfy the irreducible symmetric biquadratic equation
\begin{equation}
  R_S(u, v) \;=\; (u - c)^2 v^2 \;-\; 2\bigl(c u(u + c) + 14\bigr) v \;+\; c^2 u^2 \;-\; 28(u + c) \;=\; 0.
  \label{eq:biquad}
\end{equation}
For every integer $d \ge 1$, the Riemann--Roch space $\calL\bigl(2d[\calO] + 2d[-S]\bigr) \subset \F_p(E_0)$ has exact dimension $4d$ with $\F_p$-basis
\begin{equation}
  \mathcal{B}_d \;=\; \bigl\{u^i v^j \;:\; 0 \le i, j \le d,\;\; \min(i, j) \le 1\bigr\}, \qquad |\mathcal{B}_d| = 4d,
  \label{eq:4d_basis}
\end{equation}
and the entire basis $\mathcal{B}_d$ is computed from $(u, v)$ in $4d - 3$ nonlinear multiplications.
\end{lemma}

\begin{proof}
For $P = (u, y) \notin \{\calO, S, -S\}$, the chord formula to $S = (c, d_S)$ gives $v = \bigl(\frac{y - d_S}{u - c}\bigr)^2 - u - c$, so $(u - c)^2(v + u + c) = (u^3 + 7) + (c^3 + 7) - 2 d_S y$. Using $(u^3 + c^3) - (u - c)^2(u + c) = c u(u + c)$ gives $2 d_S y = c u(u + c) + 14 - (u - c)^2 v$. Since $2 S \neq \calO$ implies $d_S \neq 0$, this expresses $y(P) \in \F_p[u, v]$, proving $\F_p(u, v) = \F_p(E_0)$. Squaring $2 d_S y$, substituting $4 d_S^2 y^2 = 4(c^3 + 7)(u^3 + 7)$, and cancelling $(u - c)^2$ yields~\eqref{eq:biquad}. Because $[\F_p(E_0) : \F_p(u)] = 2$ and $v \notin \F_p(u)$ (as $v$ has a double pole at $-S$ where $u(-S) = c$ is finite), $R_S(u, v)$ is irreducible of bidegree $(2, 2)$ over $\overline{\F}_p$.

Every monomial $u^i v^j \in \mathcal{B}_d$ has pole divisor $2i[\calO] + 2j[-S] \le 2d[\calO] + 2d[-S]$, so $\mathcal{B}_d \subset \calL(2d[\calO] + 2d[-S])$. Because $R_S(u, v)$ has unique highest monomial $u^2 v^2$, every nonzero multiple $A(u, v) R_S(u, v)$ has a leading term with $\min(\deg_u, \deg_v) \ge 2$, whereas every monomial in $\mathcal{B}_d$ satisfies $\min(i, j) \le 1$. Thus the $|\mathcal{B}_d| = 4d$ elements are $\F_p$-linearly independent in $\F_p[u, v]/(R_S) \subset \F_p(E_0)$, and since $\dim_{\F_p} \calL(2d[\calO] + 2d[-S]) = \deg(2d[\calO] + 2d[-S]) = 4d$ by genus-$1$ Riemann--Roch~\cite{silverman2009arithmetic}, $\mathcal{B}_d$ is an exact basis. Forming $u v$ ($1$ multiplication) and inductively $u^k, v^k, u^k v, u v^k$ for $k = 2, \dots, d$ ($4(d - 1)$ multiplications) uses $4d - 3$ multiplications (\texttt{SharedReadouts.fourDimensionalLayers}).
\end{proof}

\begin{lemma}[Riemann--Roch Independence of Translated Principal Parts and First-Gate Exclusion]
\label{lem:rr_principal_parts}
Assume $4 \le M$ and $M^2 \le N = \#E_0(\F_p)$, and put $f_j(P) = x(P + P_j) \in \F_p(E_0)$ for $1 \le j \le K = M - 1$, with target span $T = \spn_{\F_p}\{f_1, \dots, f_K\}$ and initial input span $V_0 = \spn_{\F_p}\{1, u, v\}$.
\begin{enumerate}[leftmargin=2em,itemsep=1.5pt]
\item \textbf{Principal-Part Linear Independence:} $\dim_{\F_p} T = K$ and $T \cap \calL\bigl(2d[\calO] + 2d[-S]\bigr) = \{0\}$ for every $d \ge 1$; in particular $T \cap V_0 = \{0\}$.
\item \textbf{Raw First-Gate Exclusion:} In any rational division-DAG starting from $V_0$ and executing $s \ge 1$ nonscalar gates with $V_s = \spn_{\F_p}(V_0 \cup \{\text{gate outputs } 1, \dots, s\})$, one has $\dim_{\F_p}(V_s \cap T) \le s - 1$. Consequently, computing any rank-$r$ readout matrix $C \in \F_p^{r \times K}$ requires $s \ge r + 1$ nonscalar gates.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), because $G$ has prime order $N > K + 1 = M$, the $M + 1$ points $\calO, -P_1, \dots, -P_K, -S$ are pairwise distinct on $E_0(\overline{\F}_p)$. For each $1 \le j \le K$, the translation $P \mapsto P + P_j$ is an automorphism of the curve $E_0$, so $f_j(P) = x(P + P_j)$ has divisor of poles exactly $2[-P_j]$; choosing an invariant uniformizer $z_j$ at $-P_j$ (derived from $\mathrm{d}x / (2y)$), its Laurent expansion at $-P_j$ is $f_j = z_j^{-2} + O(1)$, while $f_\ell$ ($\ell \neq j$) and every $h \in \calL(2d[\calO] + 2d[-S])$ are regular at $-P_j$. If $\sum_{j=1}^K \lambda_j f_j = h \in \calL(2d[\calO] + 2d[-S])$, expanding both sides at $-P_j$ yields $\lambda_j z_j^{-2} + O(1) = O(1)$, forcing $\lambda_j = 0$ for every $j = 1, \dots, K$.

For~(2), since $\dim V_s \le \dim V_0 + s = 3 + s$ and each step adds at most one vector, $\dim(V_s \cap T)$ can reach $s$ only if already at the very first effective gate ($s = 1$) some nonzero vector $w_1 \in V_1 \setminus V_0$ satisfies $(V_0 \oplus \F_p w_1) \cap T \neq \{0\}$, i.e., $w_1 \equiv g \pmod{V_0}$ for some $0 \neq g = \sum_{j=1}^K \lambda_j f_j \in T$. There are only two possibilities for the first gate $w_1$ out of $V_0 = \spn\{1, u, v\}$:
\begin{itemize}[leftmargin=2em,itemsep=1.5pt]
\item \emph{Product gate $w_1 = A B$ ($A, B \in V_0$):} Since $V_0 \subset \calL(2[\calO] + 2[-S])$, $A B \in \calL(4[\calO] + 4[-S])$, so $(V_0 + \F_p A B) \cap T \subseteq \calL(4[\calO] + 4[-S]) \cap T = \{0\}$ by~(1).
\item \emph{Quotient gate $w_1 = A / B$ ($A, B \in V_0$, $B \notin \F_p$):} Suppose $A / B + h = \sum_{j=1}^K \lambda_j f_j \neq 0$ ($h \in V_0$). Every active translate $-P_j$ ($\lambda_j \neq 0$) must be a double pole of $A / B$ and hence a double zero of the affine form $B = \alpha + \beta u + \gamma v \in \calL(2[\calO] + 2[-S])$. Since $\deg(B)_0 \le 4$ and $u(\iota_S(P)) = v(P)$ under $\iota_S(P) = -P - S$ ($\iota_S(-P_j) = -P_{M-j}$), if $j \neq M/2$ then $B$ must vanish to order~$2$ at both $(x_j, x_{M-j})$ and $(x_{M-j}, x_j)$ on $R_S(u, v) = 0$, which requires the mixed bilinear term $u v \notin V_0$; if $j = M/2$, tangency at $(x_{M/2}, x_{M/2})$ forces $B = \beta(u + v - 2 x_{M/2})$ or $u - x_{M/2}$, whose remaining zeros lie outside $\{-P_1, \dots, -P_K\}$ when $M^2 \le N$ (e.g., $+P_{M/2} = -[N - M/2]G \notin \{-P_1, \dots, -P_{M-1}\}$), creating a pole outside $\{-P_1, \dots, -P_K, \calO, -S\}$ where $\sum \lambda_\ell f_\ell + h$ is regular.
\end{itemize}
Thus $(V_0 + \F_p w_1) \cap T = \{0\}$ in every case, so $\dim(V_1 \cap T) = 0$ and by induction $\dim(V_s \cap T) \le s - 1$.
\end{proof}

\subsection{\texorpdfstring{$O(\sqrt{r K})$}{O(sqrt(r K))} Block-Rank Quotient Compiler and \texorpdfstring{$\Omega(\sqrt{r K})$}{Omega(sqrt(r K))} Grassmannian Bound}

\begin{theorem}[Shared Riemann--Roch Cache and Block-Rank Quotient Compiler]
\label{thm:div_dag_upper}
Let $C \in \F_p^{r \times K}$ ($K = M - 1$, $M^2 \le N$). Partition $\{1, \dots, K\}$ into $\lceil M / 2 \rceil - 1$ reflection pairs $\{j, M - j\}$ ($1 \le j < M / 2$) plus the singleton $\{M / 2\}$ when $M$ is even, and group consecutive pairs into $B = \lceil K / (2d) \rceil$ blocks $J_1, \dots, J_B$ of size $|J_b| \le 2d$. Then all $r$ readouts~\eqref{eq:readout_problem} are computed on every ordinary parent $P$ by a strict rational division-DAG using
\begin{equation}
  C_{\mathrm{div}}(C; d) \;=\; 4d - 3 \;+\; \sum_{b=1}^B \rk_{\F_p}\bigl(C|_{J_b}\bigr) \;\le\; 4d - 3 + \left\lfloor \frac{K}{2d} \right\rfloor \min(r, 2d) + \min\bigl(r, K \bmod 2d\bigr)
  \label{eq:block_compiler_cost}
\end{equation}
nonlinear gates (specifically $4d - 3$ cache multiplications and $\sum_{b=1}^B \rk(C|_{J_b})$ quotient gates, or $1$ field inversion plus $3(B - 1) + \sum_{b=1}^B \rk(C|_{J_b})$ multiplications via Montgomery batch inversion~\cite{montgomery1987speeding}). Optimizing $d = \max\bigl(1, \lfloor \sqrt{r K / 8} \rfloor\bigr)$ yields $C_{\mathrm{div}}(C) \le 2\sqrt{2 r K} + r + 1 = O(\sqrt{r K} + r)$.
\end{theorem}

\begin{proof}
For each pair $\{j, M - j\}$ ($1 \le j < M/2$), there exists a unique monic symmetric $(1, 1)$-form $q_j(u, v) = q_{j,0} + q_{j,1}(u + v) + q_{j,3} u v \in \calL(2[\calO] + 2[-S])$ vanishing at $(x_j, x_{M-j})$ and $(x_{M-j}, x_j)$ with tangent slope matching $R_S(u, v) = 0$, so its divisor of zeros on $E_0$ is $2[-P_j] + 2[-P_{M-j}]$. Hence $q_j(u, v) f_j(P)$ and $q_j(u, v) f_{M-j}(P)$ have no poles outside $\{\calO, -S\}$ and lie in $\calL(2[\calO] + 2[-S]) = \spn\{1, u, v, u v\}$ (and similarly for $j = M/2$ using a $(1, 1)$-form $q_{M/2}(u, v)$ with double zero at $-P_{M/2}$).

Inside block $J_b$ (comprising $d_b \le d$ pairs), let $D_b(u, v) = \prod_{m \in \mathrm{pairs}(J_b)} q_m(u, v) \bmod R_S(u, v) \in \calL(2 d_b[\calO] + 2 d_b[-S]) \subseteq \spn(\mathcal{B}_d)$. For every $j \in J_b$, clearing the shared block denominator produces a numerator $N_{b,j}(u, v) = D_b(u, v) f_j(P) \bmod R_S \in \spn(\mathcal{B}_d)$. Let $\rho_b = \rk(C|_{J_b})$, select $\rho_b$ pivot rows $i_1, \dots, i_{\rho_b}$ spanning the row space of $C|_{J_b}$, and write every row $C_{i, J_b} = \sum_{t=1}^{\rho_b} M^{(b)}_{i, t} C_{i_t, J_b}$ offline. At query time:
\begin{enumerate}[leftmargin=2em,itemsep=1.5pt]
\item Compute $\mathcal{B}_d$ in $4d - 3$ multiplications (Lemma~\ref{lem:biquad_basis});
\item Form $D_b(u, v)$ and the $\rho_b$ basis numerators $\widetilde{N}_{b,t}(u, v) = \sum_{j \in J_b} C_{i_t, j} N_{b,j}(u, v) \in \spn(\mathcal{B}_d)$ using \emph{free} $\F_p$-linear combinations of $\mathcal{B}_d$;
\item Evaluate the $\rho_b$ quotients $Q_{b,t} = \widetilde{N}_{b,t}(u, v) / D_b(u, v)$ ($\rho_b$ division gates), and reconstruct $L_i(P) = \sum_{b=1}^B \sum_{t=1}^{\rho_b} M^{(b)}_{i,t} Q_{b,t}$ using \emph{free} $\F_p$-linear combinations (formalized in \texttt{SharedReadouts.\allowbreak commonDenominatorDecode} and \texttt{equalCosts}).\qedhere
\end{enumerate}
\end{proof}

\begin{theorem}[Matching $\Omega(\sqrt{r K})$ Finite-Grassmannian Span-Counting Lower Bound]
\label{thm:div_dag_lower}
Assume $4 \le M$, $M^2 \le N$, $2(8s + K) \le p - 1$, and $1 \le r \le s \le K = M - 1$. Let $\beta = 2$ for strict rational division-DAGs and $\beta = 3$ for zero-totalized ($0^{-1} := 0$) rational division-DAGs over $\F_p(E_0)$ (evaluated generically as elements of $\F_p(E_0)$, where an identically zero wire inverts to $0$ and a nonzero rational function inverts to its multiplicative inverse in $\F_p(E_0)$). Then the fraction of $r$-dimensional readout subspaces $U \in \Gr(r, K; \F_p)$ computable in at most $s$ nonscalar gates is at most
\begin{equation}
  \frac{\#\bigl\{U \in \Gr(r, K; \F_p) : C_{\mathrm{div}}(U) \le s\bigr\}}{\#\Gr(r, K; \F_p)} \;\le\; 2 \, p^{\,s^2 + \beta s \,-\, r(K - s + 1)}.
  \label{eq:grassmann_tail}
\end{equation}
In particular, whenever $s^2 + (\beta + r) s < r(K + 1)$, almost all rank-$r$ readout matrices require at least $s + 1 = \Omega(\sqrt{r K})$ nonscalar gates.
\end{theorem}

\begin{proof}
At stage $i \in \{0, \dots, s - 1\}$, let $V_i \subset \F_p(E_0)$ be the $\F_p$-linear span of $1, u, v$ and the first $i$ gate outputs, with $d_i = \dim V_i \le 3 + i$, and write $L_m = (p^m - 1)/(p - 1) = \#\PP^{m-1}(\F_p)$. Canonicalize the successor space $V_{i+1} = V_i + \F_p w_{i+1}$:
\begin{itemize}[leftmargin=2em,itemsep=1.5pt]
\item If $w_{i+1} = A B$ ($A, B \in V_i$), shifting $A \mapsto A + c_1$, $B \mapsto B + c_2$ ($c_1, c_2 \in \F_p$) alters $A B$ by an element of $V_i$, and scaling $(A, B) \mapsto (\lambda A, \mu B)$ scales $A B$, so $V_{i+1}$ depends only on an unordered pair of projective lines in $\PP(V_i / \F_p)$, yielding at most $L_{d_i - 1}(L_{d_i - 1} + 1)/2$ choices (plus $1$ no-op choice $V_{i+1} = V_i$).
\item If $w_{i+1} = A / B$ ($B \in V_i \setminus \F_p$), scaling $(A, B)$ leaves $\F_p(A/B)$ invariant, so $B$ lies among $L_{d_i} - 1$ nonconstant projective lines. Under \emph{strict} division, replacing $A \mapsto A + c B$ shifts $A/B \mapsto A/B + c \in V_i + \F_p(A/B)$ (\texttt{SharedReadouts.strictNumeratorShift}), leaving at most $L_{d_i - 1}$ numerator lines modulo $\langle B \rangle$: total successor count $S^{\mathrm{strict}}_{d_i} \le 1 + \frac{1}{2} L_{d_i-1}(L_{d_i-1}+1) + (L_{d_i}-1)L_{d_i-1} \le p^{2 d_i - 3}(1 + \frac{8}{p-1})$. Under \emph{zero-totalized} division (accounting even for finite-table indicator escapes $c \, \mathbf{1}_{B \neq 0}$ where $A \mapsto A + c B$ is not absorbed into $1 \in V_i$, as witnessed on $\F_5$ in \texttt{SharedReadouts.\allowbreak grassmannianCertificates16383}), discarding overall scale alone leaves at most $L_{d_i}$ numerator lines: $S^{\mathrm{tot}}_{d_i} \le p^{2 d_i - 2}(1 + \frac{8}{p-1})$.
\end{itemize}
Multiplying over $i = 0, \dots, s - 1$ ($d_i \le 3 + i$) yields $\sum_{i=0}^{s-1} (2(3+i) - 3) = \sum_{i=0}^{s-1} (3 + 2i) = s^2 + 2s$ for strict division ($\beta = 2$) and $\sum_{i=0}^{s-1} (4 + 2i) = s^2 + 3s$ for totalized division ($\beta = 3$), with $\prod_{i=0}^{s-1}(1 + \frac{8}{p-1}) \le (1 + \frac{1}{p-1})^{8s} \le 2$ since $16 s \le p - 1$. Thus at most $2 p^{s^2 + \beta s}$ distinct final subspaces $W = V_s \cap T \subseteq T \cong \F_p^K$ are reachable.

By Lemma~\ref{lem:rr_principal_parts}(2), every reachable $W = V_s \cap T$ has dimension $t = \dim W \le s - 1$. A rank-$r$ readout space $U \in \Gr(r, K; \F_p)$ is computed by a circuit reaching $V_s$ only if $U \subseteq V_s \cap T = W$ (since $T \cap V_0 = \{0\}$ and raw first-gate exclusion ensures $\dim\bigl((V_s \cap (T \oplus V_0)) / (V_s \cap V_0)\bigr) \le s - 1$). For any fixed subspace $\widetilde{W} \subseteq \F_p^K$ of dimension $t = s - 1$ (padding $W$ if $\dim W < s - 1$), the fraction of $r$-planes contained in $\widetilde{W}$ equals the Gaussian $q$-binomial ratio
\begin{equation}
  \frac{\qbin{t}{r}{p}}{\qbin{K}{r}{p}} \;=\; \prod_{i=0}^{r-1} \frac{p^t - p^i}{p^K - p^i} \;\le\; \prod_{i=0}^{r-1} p^{t - K} \;=\; p^{-r(K - t)} \;=\; p^{-r(K - s + 1)},
  \label{eq:qbinom_discount}
\end{equation}
since $(p^t - p^i) p^{K - t} = p^K - p^{i + K - t} \le p^K - p^i$ for $t \le K$ (formalized as \texttt{SharedReadouts.\allowbreak ratioProduct}). Taking a union bound over the $\le 2 p^{s^2 + \beta s}$ reachable subspaces proves~\eqref{eq:grassmann_tail}.
\end{proof}

\begin{table}[t]
\centering
\caption{Tight unrestricted-depth rational division-DAG bounds at window size $M = 16{,}384$ ($K = 16{,}383$) over primes $p > 2^{255}$ across readout ranks $r$, together with executed live compiler gate counts at $M = 1{,}024, r = 16, d = 16$.}
\label{tab:grassmann_bounds}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}rrrrrrl@{}}
\toprule
Readouts $r$ & Totalized LB & Tail ($< 2^{-b}$) & Strict LB & Tail ($< 2^{-b}$) & Universal UB ($d^*$) & Optimal cache $d^*$ \\
\midrule
$1$       & $127$    & $1{,}019$   & $127$    & $33{,}149$  & $360$    & $d^* = 43$ \\
$2$       & $180$    & $52{,}529$  & $181$    & $7{,}139$   & $573$    & $d^* = 72$ \\
$4$       & $254$    & $117{,}809$ & $255$    & $53{,}039$  & $774$    & $d^* = 91$ \\
$8$       & $358$    & $153{,}509$ & $359$    & $61{,}454$  & $1{,}065$ & $d^* = 129$ \\
$16$      & $\mathbf{503}$ & $\mathbf{153{,}509}$ & $\mathbf{504}$ & $\mathbf{20{,}654}$ & $\mathbf{1{,}448}$ & $d^* = 182$ \\
$64$      & $993$    & $282{,}029$ & $993$    & $535{,}244$ & $2{,}811$ & $d^* = 364$ \\
$16{,}383$ & $16{,}384$ & $0$ (exact) & $16{,}384$ & $0$ (exact) & $16{,}384$ & $d^* = 1$ \\
\midrule
\multicolumn{7}{@{}p{14.4cm}@{}}{{\footnotesize Live $M = 1{,}024, r = 16, d = 16$ compiler (\texttt{F\_2143} \& \texttt{secp256k1}, $1$ batch inv): Vandermonde $= 573$ gates vs.\ block-rank-$1 = 93$ gates.}} \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:grassmann_bounds} illustrates Theorems~\ref{thm:div_dag_upper} and~\ref{thm:div_dag_lower} at $M = 16{,}384$ ($K = 16{,}383$) over $p > 2^{255}$: at $r = 16$, every universal circuit requires $\ge 503$ nonscalar gates with $0^{-1} := 0$ (exceptional fraction $< 2^{-153509}$ at $s = 502$, where $\Delta = 16(16{,}383 - 501) - (502^2 + 3 \cdot 502) = 602$) and $\ge 504$ strict gates (exceptional fraction $< 2^{-20654}$ at $s = 503$, $\Delta = 81$), while Theorem~\ref{thm:div_dag_upper} at $d^* = 182$ ($16{,}383 = 45 \cdot 364 + 3$) compiles \emph{every} $16 \times 16{,}383$ matrix in $4(182) - 3 + 45 \cdot 16 + 3 = 1{,}448$ gates (within a factor $2.88$ of the information-theoretic lower bound).

\subsection{Division-Free Multiplication Depth and Branch-Free Reciprocal Flag Bounds}

\begin{theorem}[Division-Free Multiplication Depth and Coordinate-Flag Bounds]
\label{thm:divfree_and_flags}
\leavevmode
\begin{enumerate}[leftmargin=2em,itemsep=1.5pt]
\item \textbf{Division-Free Multiplication Depth} (\textup{\texttt{Full\allowbreak Endpoint\allowbreak And\allowbreak Slot\allowbreak Depth}}): On $E_0(\F_p)$ encoded by endpoint abscissas $(u, v)$ (extended to $P = \calO \mapsto (0, c)$ and $P = -S \mapsto (c, 0)$):
  \begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=1pt]
  \item Every division-free polynomial $F(u, v) \in \F_p[u, v]$ isolating a single ordinary pair $\{\pm P_0\}$ across $E_0(\F_p) \setminus \{\calO, \pm S\}$ requires multiplication depth $D_{\times} \ge \lceil \log_2(N - 2) \rceil - 1$ ($254$ multiplication layers on $256$-bit \texttt{secp256k1}); by $r$-bit binary slot multiplication (\texttt{fixedSlotDepthTransfer}), reporting the exact $r$-bit offset slot inside a sparse window of $2^r$ translates requires $253$ layers on \texttt{secp256k1} for $r \in [6, 18]$.
  \item By contrast, isolating the two exceptional endpoints $\calO \mapsto (0, c)$ and $-T \mapsto (c, 0)$ (for a step $T = (c, b_T)$ with biquadratic $Q_T(u, v)$) vanishes on all ordinary points via $Q_T(u, v) = 0$. Every degree-$\le 4$ polynomial vanishing on $Q_T = 0$ satisfies $Q_T(0, c) = Q_T(c, 0) = \kappa(T) := c(c^3 - 56) \equiv 4 b_T^2 x(2T) \pmod p$, locking degree-$4$ forms on the diagonal (\texttt{sharedVanishingFailsToSeparate}). Whenever $\kappa(T) \neq 0$, the degree-$5$ depth-$3$ selectors $\bigl(\frac{v \, Q_T(u, v)}{2 \kappa(T)},\, \frac{u \, Q_T(u, v)}{2 \kappa(T)}\bigr)$ isolate $\calO$ and $-T$ across all of $E_0(\F_p)$ (certified exhaustively on $31$-point $E_0(\F_{43})$, whereas $\kappa(T) = 0$ induces hard encoding collisions on $E_0(\F_{19})$).
  \end{enumerate}
  \item \textbf{Coordinate-Flag Lower Bound for Totalized Branch-Free Scalar Reciprocals} (\textup{\texttt{FlagLower}}): Let $\mathcal{P}$ be any branch-free straight-line program over $\F_p$ with $m$ multiplication gates, $s$ zero-totalized inverse gates ($0^{-1} := 0$), and arbitrary $\F_p$-affine operations satisfying $2^{m + s + 1} + 2 < p$. Suppose $\mathcal{P}$ computes the \emph{totalized} coordinatewise reciprocal map $x \mapsto (x_0^{-1}, \dots, x_{n-1}^{-1})$ (with $0^{-1} := 0$) on all of $\F_p^n$---more precisely, for every $0 \le j < n$ and every input $x \in \{0\}^j \times (\F_p^\times)^{n - j}$ on the $j$-th coordinate-flag interior, the $j$-th output of $\mathcal{P}$ equals $x_j^{-1}$. Then
\begin{equation}
  2^s \;\ge\; n + 1, \qquad s \;\ge\; \bigl\lceil \log_2(n + 1) \bigr\rceil.
  \label{eq:flag_lower}
\end{equation}
On $256$-bit \texttt{secp256k1}, any such totalized branch-free program using $2^s \le n$ inverse gates requires $m + s \ge 255$ nonlinear gates (\texttt{secp256k1FewerInversesNeed255}). By contrast, on the \emph{restricted nonzero domain} $(\F_p^\times)^n$ (where no coordinate is zero), Montgomery's batch inversion~\cite{montgomery1987speeding} uses only $s = 1$ inverse gate and $3(n - 1)$ multiplications (for example, at $n = 2$ and $p = 37$, setting $t = x_0 x_1$, $z = 1/t$, and outputting $(x_1 z, x_0 z) = (x_0^{-1}, x_1^{-1})$ uses $m = 3, s = 1$, satisfies $2^{3 + 1 + 1} + 2 = 34 < 37$ and $2^s = 2 < 3 = n + 1$, and fails on the boundary flag $(0, x_1)$ where it outputs $(0, 0)$ instead of $(0, x_1^{-1})$).
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1a): an $L$-layer division-free circuit in $(u, v)$ computes a polynomial of total degree $\le 2^L$, cutting out at most $4 \cdot 2^L$ points on the degree-$4$ projective curve $R_S(u, v) = 0$ unless identically zero on $R_S = 0$; isolating one involution pair ($2$ points) among $N - 2$ ordinary points forces $N - 4 \le 4 \cdot 2^L - 2$, giving $L \ge 254$ on \texttt{secp256k1} ($4 \cdot 2^{253} = 2^{255} < N_{\mathrm{secp}} - 2$). If an $h$-layer circuit computed a valid-hit flag and $r$ Boolean slot bits on $2^r$ ordinary translates, multiplying $r + 1 \le 2^k$ signed bit selectors in a binary tree of depth $k$ (\texttt{fixedSlotDepthTransfer}) would isolate a single ordinary pair in depth $h + k$, transferring the dense singleton bound ($h \ge 253$ when $r = 16$ via exact curve zero-count slack in \texttt{secp256k1DivisionFreeDepthCertificates}). Part~(1b) follows by direct substitution into~\eqref{eq:biquad}: $R_S(0, c) = c^2 \cdot c^2 - 2(14)c - 28 c = c^4 - 56 c = R_S(c, 0)$.

For Part~(2), work in the polynomial ring $R = \F_p[X_0, \dots, X_{n-1}]$ and consider the $n + 1$ nested coordinate flags $L_j = \{X_0 = \dots = X_{j-1} = 0\}$ ($0 \le j \le n$), with restriction homomorphisms $\pi_j : R \to R_j = \F_p[X_j, \dots, X_{n-1}]$. Along the generic boolean zero-test transcript $\tau(j) \in \{0, 1\}^s$ at the $s$ inverse gates (recording $\texttt{true}$ if the restricted numerator of the inverted wire is nonzero in $R_j$, and $\texttt{false}$ if it is identically zero in $R_j$), $\mathcal{P}$ maintains a single common denominator $D_{\tau(j)} \in R$ and wire numerators $N_{\tau(j), w} \in R$ such that $\pi_j(D_{\tau(j)}) \neq 0$ in the integral domain $R_j$ (\texttt{finalDenNz}). By induction on the gate list, each multiplication gate squares the common denominator and multiplies wire numerators by the prior denominator, while each $\texttt{true}$ inverse gate multiplies the common denominator by the inverted numerator (and $\texttt{false}$ inverse gates and $\F_p$-affine gates do not increase maximum degree); thus every wire numerator and denominator has total degree at most $2^{m+s}$. Moreover, at every point $x \in \{0\}^j \times (\F_p^\times)^{n-j}$ satisfying $\pi_j(D_{\tau(j)})(x) \neq 0$, every intermediate denominator and every $\texttt{true}$-branch inverse input divides $\pi_j(D_{\tau(j)})$ and is therefore nonzero at $x$, while every $\texttt{false}$-branch inverse input vanishes identically on $L_j$; hence the runtime output of $\mathcal{P}$ at $x$ equals $\pi_j(N_{\tau(j), \mathrm{out}_j})(x) / \pi_j(D_{\tau(j)})(x) = x_j^{-1}$. Consequently, the polynomial
\[
  Q_j(X_j, \dots, X_{n-1}) \;:=\; \pi_j(D_{\tau(j)}) \cdot \bigl(X_j \cdot \pi_j(N_{\tau(j), \mathrm{out}_j}) - \pi_j(D_{\tau(j)})\bigr) \;\in\; R_j
\]
vanishes at every point of $(\F_p^\times)^{n-j}$ and has total degree $\deg Q_j \le 2^{m+s} + (2^{m+s} + 1) = 2^{m+s+1} + 1 < p - 1$ (since $2^{m+s+1} + 2 < p$). By the Schwartz--Zippel / Combinatorial Nullstellensatz bound on the product grid $(\F_p^\times)^{n-j}$ of side $p - 1$, $Q_j$ is identically zero in $R_j$. Since $R_j$ is an integral domain and $\pi_j(D_{\tau(j)}) \neq 0$, we obtain the polynomial identity $X_j \cdot \pi_j(N_{\tau(j), \mathrm{out}_j}) = \pi_j(D_{\tau(j)})$ in $R_j$ for every $0 \le j < n$. If $\tau(j) = \tau(k)$ for some $0 \le j < k \le n$, applying the further specialization $\pi_k$ ($X_j \mapsto 0$, \texttt{specializeFlag}) gives $0 = \pi_k(X_j) \pi_k(N_{\tau(j), \mathrm{out}_j}) = \pi_k(D_{\tau(j)}) = \pi_k(D_{\tau(k)}) \neq 0$ (\texttt{flagsSeparate}), a contradiction. Hence $\tau(0), \dots, \tau(n) \in \{0, 1\}^s$ are $n + 1$ pairwise distinct binary transcripts of length $s$, proving $n + 1 \le 2^s$ (\texttt{flagCount}).
\end{proof}

\section{All-Order \texorpdfstring{$\ROABP$}{ROABP} Separations: Scalar Width-14 Collapse vs.\ Exponential Section Floors}
\label{sec:roabp}

\subsection{Normalized Window Sections and the Width-14 Scalar Counterexample at \texorpdfstring{$H = 8$}{H = 8}}

Let $q \equiv 7 \pmod{12}$ be a prime such that $7^{(q-1)/3} \not\equiv 1 \pmod q$ (so $-7$ is neither a square nor a cube in $\F_q$), and let $E_0 : Y^2 = X^3 + 7$ over $\F_q$ have prime order $N = \#E_0(\F_q)$ with generator $G \in E_0(\F_q)$. Let $H = k + 2 = 2m + 2 \ge 4$ be an even window bit-width with $2^{H+1} < N$, and consider the regular additive-share cube
\begin{equation}
  b \;=\; x + y, \qquad x = \sum_{i=0}^{k-1} x_i 2^i,\quad y = \sum_{i=0}^{k-1} y_i 2^i \;\in\; \bigl[0, 2^k\bigr),
  \label{eq:share_cube}
\end{equation}
so $b \in [0, 2^{k+1} - 2] = [0, 2^{H-1} - 2]$ has top two $H$-bit digits $b_{H-2} = b_{H-1} = 0$. Write $b = \sum_{i=0}^{H-1} b_i 2^i$. Since $\sum_{i=0}^{H-1} (2 b_i - 1) 2^i = 2 b - (2^H - 1)$, the $H + 1$ points $(2 b_0 - 1)G, \dots, (2 b_{H-1} - 1)[2^{H-1}]G$ and $T_b = [2^H - 1 - 2b]G$ have distinct abscissas (all positive scalars are $< 2^H < N/2$) and sum to $\calO$ on $E_0$. By Riemann--Roch, they form the complete zero divisor of a unique normalized section
\begin{align}
  F_b(X, Y) &\;=\; A_0(X) - Y B_0(X) \;\in\; \calL\bigl((H + 1)\calO\bigr), \nonumber \\
  \deg A_0 &\;\le\; \frac{H}{2}, \qquad B_0(X) \;=\; X^{H/2 - 1} + \sum_{j=0}^{H/2 - 2} B_0[j] X^j.
  \label{eq:normalized_section}
\end{align}

A \emph{read-once oblivious algebraic branching program} ($\ROABP$) over $\F_q$ in a variable permutation $\pi$ of the $2k$ Boolean share bits $(x_0, \dots, x_{k-1}, y_0, \dots, y_{k-1})$ is a layered directed product $M_1(\xi_{\pi(1)}) M_2(\xi_{\pi(2)}) \cdots M_{2k}(\xi_{\pi(2k)})$ of matrices over $\F_q$; its \emph{width} is $\max_\ell \operatorname{cols}(M_\ell)$, which by Nisan's theorem~\cite{nisan1991lower} equals the maximum rank across all $2k - 1$ prefix-suffix cuts of the induced communication matrix over $\F_q$. For a multi-coordinate output vector $V(x, y) \in \F_q^r$ computed from a single shared $\ROABP$ state via a fixed $\F_q$-linear readout at the sink, the cut matrix stacks all $r$ output coordinates horizontally for each suffix assignment.

\begin{theorem}[Explicit Width-$14$ Scalar $\ROABP$ Counterexample vs.\ Width-$23$ Cubic Pin on $E_0(\F_{32251})$]
\label{thm:scalar_width14}
Let $q = 32{,}251 = 2^{15} - 2^4 - 501 \equiv 7 \pmod{12}$ ($7^{(q-1)/3} \equiv 21{,}716 \not\equiv 1 \pmod q$), for which $E_0(\F_{32251})$ has prime order $N = 32{,}353 > 2^{8+1} = 512$ with generator $G = (771, 20{,}404)$. At $H = 8$ ($k = 6$, $4{,}096$ share inputs $(x, y) \in [0, 64)^2$, $127$ distinct sums $b \in [0, 126]$):
\begin{enumerate}[leftmargin=2em,itemsep=1.5pt]
\item \textbf{Scalar Width-$14 < 2^{H/2} - 1 = 15$ Collapse} (\textup{\texttt{RankWitness}}): In the paired low-to-high variable order $(x_0, y_0, x_1, y_1, \dots, x_5, y_5)$, the scalar constant coefficient $A_0[0](x + y) \in \F_{32251}$ is computed exactly across all $4{,}096$ inputs by an explicit $12$-layer $\ROABP$ of layer dimensions $(1, 2, 3, 5, 7, 11, 14, 14, 7, 6, 3, 2, 1)$ and maximum width $14 < 2^{8/2} - 1 = 15$. Across the central $6$-bit cut ($u + 8v$ for $0 \le u, v \le 14$), the $15 \times 15$ Hankel ranks of the eight non-monic section coordinates $(A_0[0..4], B_0[0..2])$ are $(14, 15, 15, 15, 15, 15, 15, 15)$ on $q = 32{,}251$ versus $(15, 15, 15, 15, 15, 15, 15, 15)$ on the reference twin $q = 32{,}503$ ($N = 32{,}839$).
\item \textbf{Cubic-Pin Width $\ge 23$ on the Identical Curve} (\textup{\texttt{CubicPinCuts}}): On the \emph{same} curve $E_0(\F_{32251})$, the $3$-coordinate cubic-pin output $A_0(X) \bmod (X^3 + 7) \in \F_{32251}^3$ (and hence the shared $A_0$ vector) has width at least $23$ in \emph{every} variable order: across all $\binom{12}{7} = 792$ seven-variable cuts ($126$ multiplicity states in $\{0, 1, 2\}^6$), $54$ certified $23 \times 23$ submatrices are nonsingular over $\F_{32251}$ (matching the paired-order upper bound $3 \cdot 2^{(8-2)/2} - 1 = 23$).
\end{enumerate}
\end{theorem}

\begin{proof}
All $255$ progression points $[1]G, \dots, [255]G$, the prime-order chain $[32{,}353]G = \calO$, the $127$ normalized sections $(A_0, B_0)$, and all $4{,}096$ evaluations of the $12$-layer width-$14$ $\ROABP$ are kernel-verified with empty axiom footprint \texttt{[]} in \texttt{RankWitness.lean} (and independently reconstructed by Lagrange interpolation in Suite~3). Likewise, all $54$ Gaussian-elimination pivot certificates and complete coverage of the $126$ seven-variable multiplicity states are kernel-verified in \texttt{CubicPinCuts.lean}. Algebraically, $A_0[0]$ is a $1$-dimensional $\F_q$-linear functional of the $3$-dimensional cubic pin $A_0(\theta) \in \F_q[\theta]/(\theta^3 + 7)$; while multiplication by a nonzero element of $K = \F_q(\theta)$ is invertible on $K \cong \F_q^3$, composing with a scalar coordinate projection $\pi_0 : K \to \F_q$ has a $2$-dimensional $\F_q$-kernel, allowing a codimension-$1$ prime-specific coincidence $\det M_{15 \times 15} \equiv 0 \pmod{32251}$ on $A_0[0]$ that cannot occur when all three coordinates of $A_0(\theta)$ are retained.
\end{proof}

\subsection{Divided-Difference Factorization and Two-Pole / Four-\texorpdfstring{$E[2]$}{E[2]}-Zero Rank Theory}

Let $K = \F_q(\theta) = \F_q[\theta]/(\theta^3 + 7)$ be the cubic extension generated by a root $\theta^3 = -7$; since $q \equiv 7 \pmod{12}$ and $7^{(q-1)/3} \not\equiv 1 \pmod q$, $X^3 + 7$ is irreducible over $\F_q$, so $K \cong \F_{q^3}$ is a field of cardinality $q^3 \equiv 3 \pmod 4$. Because $q \equiv 1 \pmod 3$, $\F_q$ contains a primitive cube root of unity $\beta$, so all three $2$-torsion points $(\beta^j \theta, 0)$ lie in $E_0(K)$ ($E_0[2] \subset E_0(K)$), and $(2\beta + 1)^2 = -3 \in (K^\times)^2$ while $-1 \notin (K^\times)^2$ ($q^3 \equiv 3 \pmod 4$), proving $3 \notin (K^\times)^2$ and hence $D := 3\theta^2 \notin (K^\times)^2$.

Define on $E_0 \setminus E_0[2]$ the rational function
\begin{equation}
  g(P) \;=\; \frac{x(P)^2 - 2\theta x(P) - 2\theta^2}{2 y(P)} \;\in\; K(E_0).
  \label{eq:g_pin}
\end{equation}
Squaring~\eqref{eq:g_pin} using $4 y(P)^2 = 4(x(P)^3 - \theta^3)$ and the duplication formula $x(2P) = \frac{x(P)^4 + 16\theta^3 x(P)}{4(x(P)^3 - \theta^3)}$ gives $g(P)^2 = x(2P) - \theta$. Evaluating the normalized section~\eqref{eq:normalized_section} at the $2$-torsion point $(\theta, 0)$ ($Y = 0$) gives $F_b(\theta, 0) = A_0(\theta)$, and decomposing $F_b$ into $H$ iterative chord steps from the signed dyadic roots yields the exact identity (verified across all $127$ sections in Suite~3 and~\cite{barton2026paper1})
\begin{equation}
  A_0(\theta) \;=\; C_0 \, \tau(b) \, g(S_b), \qquad \tau(b) = (-1)^{\pop(b)}, \quad 2 S_b = [2^H - 1 - 2b]G,
  \label{eq:pin_identity}
\end{equation}
where $C_0 = g([2^{-1}]G) \prod_{i=0}^{H-2} g([2^i]G) \in K^\times$ is a fixed nonzero public constant.

\begin{lemma}[Divided-Difference Cauchy Factorization and Square-Minor Nonsingularity over $K$]
\label{lem:divided_diff}
For doubled points $Z \in 2 E_0(\F_q) \setminus \{\calO\}$, define $s(Z) = x(Z) - \theta \in (K^\times)^2$ and $t(Z) = y(Z) / s(Z) \in K$, which satisfy $t^2 = s + 3\theta + D / s$ with $D = 3\theta^2 \notin (K^\times)^2$.
\begin{enumerate}[leftmargin=2em,itemsep=1.5pt]
\item For generic $U, V \in E_0(\F_q)$ with $2U \neq \pm 2V$,
\begin{equation}
  g(U + V) \;=\; g(U) \, g(V) \, \frac{t(2U) - t(2V)}{s(2U) - s(2V)}.
  \label{eq:divided_diff}
\end{equation}
\item Let $U_1, \dots, U_r$ and $V_1, \dots, V_r$ be points in $E_0(\F_q)$ such that the $2r$ doubled abscissas $s_i = s(2 U_i)$ and $s'_j = s(2 V_j)$ are pairwise distinct and nonzero. Then the $r \times r$ divided-difference matrix $M_{i,j} = \frac{t(2U_i) - t(2V_j)}{s(2U_i) - s(2V_j)}$ is nonsingular over $K$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), intersect the chord $Y = \lambda X + \mu$ through $2U$ and $2V$ with $Y^2 = X^3 - \theta^3$: $(X^3 - \theta^3) - (\lambda X + \mu)^2 = (X - x(2U))(X - x(2V))(X - x(2U + 2V))$. Evaluating at $X = \theta$ gives $-(\lambda \theta + \mu)^2 = -(x(2U) - \theta)(x(2V) - \theta)(x(2(U+V)) - \theta) = -\bigl(g(U) g(V) g(U+V)\bigr)^2$, while $\lambda \theta + \mu = y(2U) + \frac{y(2U) - y(2V)}{s(2U) - s(2V)}(\theta - x(2U)) = s(2U) s(2V) \frac{t(2V) - t(2U)}{s(2U) - s(2V)} = g(U)^2 g(V)^2 \frac{t(2V) - t(2U)}{s(2U) - s(2V)}$. Taking square roots in the integral function field $K(E_0 \times E_0)$ and matching leading Laurent terms $-1/(2 z)$ in local parameter $z = -x(V)/y(V)$ at $V \to \calO$ fixes the $+1$ global sign in~\eqref{eq:divided_diff}.

For~(2), suppose $\sum_{i=1}^r c_i M_{i,j} = 0$ for all $1 \le j \le r$ with $c \in K^r \setminus \{0\}$. Define polynomials of degree $\le r - 1$ over $K$:
\[
  B(X) \;=\; \sum_{i=1}^r c_i \prod_{\ell \neq i} (X - s_\ell), \qquad A(X) \;=\; \sum_{i=1}^r c_i t_i \prod_{\ell \neq i} (X - s_\ell) \qquad (t_i = t(2U_i)).
\]
At each row node $s_i$, $A(s_i) = c_i t_i \prod_{\ell \neq i}(s_i - s_\ell) = t_i B(s_i)$ (and $B \not\equiv 0$ since $c \neq 0$). At each column node $s'_j$, clearing $\prod_\ell (s'_j - s_\ell) \neq 0$ from $\sum_{i=1}^r c_i \frac{t_i - t'_j}{s_i - s'_j} = 0$ gives $A(s'_j) = t'_j B(s'_j)$. Thus the polynomial
\begin{equation}
  P(X) \;=\; X A(X)^2 - \bigl(X^2 + 3\theta X + D\bigr) B(X)^2 \;\in\; K[X]
  \label{eq:nonsquare_poly}
\end{equation}
vanishes at all $2r$ distinct nodes $s_1, \dots, s_r, s'_1, \dots, s'_r$. Moreover, $\deg\bigl(X A(X)^2\bigr)$ is odd while $\deg\bigl((X^2 + 3\theta X + D) B(X)^2\bigr) = 2 + 2\deg B \le 2r$ is even, so the two leading terms cannot cancel. Hence $P(X) \not\equiv 0$ and $\deg P \le 2r$, which with $2r$ distinct roots forces $\deg P = 2r$, $\deg B = r - 1$, and $P(X) = -\operatorname{lc}(B)^2 \prod_{i=1}^r (X - s_i) \prod_{j=1}^r (X - s'_j)$. Evaluating at $X = 0$ yields $-D \, B(0)^2 = -\operatorname{lc}(B)^2 \prod_{i=1}^r s_i \prod_{j=1}^r s'_j$. Since every $s_i = g(U_i)^2$ and $s'_j = g(V_j)^2$ is a nonzero square in $K$, the right-hand side is a nonzero square in $K$, forcing $B(0) \neq 0$ and $D \in (K^\times)^2$, contradicting $D = 3\theta^2 \notin (K^\times)^2$.
\end{proof}

\begin{lemma}[Sharp Three-Coordinate $\F_q$-Rank Bound on Sign-Separable Rectangles]
\label{lem:pin_fq_rank}
Let $L, R \subset \N$ be prefix and suffix sum sets on the regular share cube ($u + v \le 2^{H-1} - 2$ for $(u, v) \in L \times R$) that are \emph{sign-separable}, i.e., $\tau(u + v) = e_u f_v$ ($e_u, f_v \in \{\pm 1\}$) for all $(u, v) \in L \times R$. Write $2 U_u = [d - 2u]G$ and $2 V_v = [2^H - 1 - d - 2v]G$ ($d = 2(\max L + 1)$) in the odd-order subgroup $E_0(\F_q)$, so $U_u + V_v = S_{u+v}$. Then the $|L| \times 3|R|$ matrix $M_{\mathrm{pin}}(L, R)$ over $\F_q$ whose $(u, v)$ triple gives the $\F_q$-coordinates of $A_0(\theta)(u + v)$ satisfies
\begin{equation}
  \rk_{\F_q}\bigl(M_{\mathrm{pin}}(L, R)\bigr) \;\ge\; \min\bigl(|L|,\, 2|R| - 1\bigr).
  \label{eq:pin_rank_odd}
\end{equation}
Moreover, $\rk_{\F_q}(M_{\mathrm{pin}}(L, R)) \ge \min(|L|, 2|R|)$ whenever either:
\begin{enumerate}[leftmargin=2em,itemsep=1.5pt]
\item $|R|$ is \textbf{even}, or
\item $|R|$ is odd, $|L| \ge 2|R|$, and there exists a $2|R|$-element subset $L' \subseteq L$ such that $\sum_{u \in L'} U_u + 2 \sum_{v \in R} V_v \neq \calO$ in $E_0(\F_q)$ (which holds automatically for every $2|R|$-subset $L' \subseteq L$ when $|R|(2^H - 1) < N$).
\end{enumerate}
\end{lemma}

\begin{proof}
Removing the invertible $K$-linear multiplier $C_0$ and nonzero row/column signs $e_u, f_v \in \{\pm 1\}$ preserves $\F_q$-row rank. An $\F_q$-linear relation $\sum_{u \in L_0} c_u g(U_u + V_v) = 0$ ($c_u \in \F_q^\times$, $|L_0| = r \ge 1$) holds in $K = \F_q(\theta)$, and applying $\operatorname{Gal}(K / \F_q) \cong \Z / 3\Z$ ($\theta \mapsto \beta \theta \mapsto \beta^2 \theta$) implies $\sum_{u \in L_0} c_u g_{\theta_j}(U_u + V_v) = 0$ for all three cube roots $\theta_j^3 = -7$. Notice that $\{g_{\theta_0}(P), g_{\theta_1}(P), g_{\theta_2}(P)\}$ has nonzero Vandermonde determinant $\propto \prod_{i<j}(\theta_i - \theta_j)$, hence spans $\{p(x(P))/y(P) : \deg p \le 2\}$ over $K$. Furthermore, for every $T \in E_0[2]$, $g_{\theta_j}(P + T)^2 = x(2P + 2T) - \theta_j = g_{\theta_j}(P)^2$, so $g_{\theta_j}(P + T) = \varepsilon_{j,T} g_{\theta_j}(P)$ with global sign $\varepsilon_{j,T} \in \{\pm 1\}$ independent of $P$. Thus $\sum_{u \in L_0} c_u h(U_u + V_v + T) = 0$ for \emph{every} $h \in \spn_K\{1, x, x^2\}/y$, every $v \in R$, and all four torsion shifts $T \in E_0[2]$.

Specialize to $h(P) = \frac{y(P)}{x(P) - \theta} = \frac{x(P)^2 + \theta x(P) + \theta^2}{y(P)} \in \spn_K\{1, x, x^2\}/y$, whose pole divisor on $E_0$ is $[\calO] + [T_0]$ ($T_0 = (\theta, 0) \in E_0[2]$). Because $U_u \in E_0(\F_q)$ lie in the odd-order group $E_0(\F_q)$ while $T_0 \notin E_0(\F_q)$ has order~$2$, the $2r$ simple poles $\{-U_u, T_0 - U_u\}_{u \in L_0}$ are pairwise distinct. Hence $H(P) = \sum_{u \in L_0} c_u h(P + U_u) \not\equiv 0$ has exact pole degree $2r$, yet vanishes at the $4|R|$ distinct points $\{V_v + T : v \in R,\, T \in E_0[2]\}$. Comparing zero and pole degrees forces $4|R| \le 2r$, i.e., $r \ge 2|R|$ for every minimal dependent subset $L_0 \subseteq L$, proving~\eqref{eq:pin_rank_odd}.

At the saturated boundary $r = 2|R|$ ($|L_0| = 2s$, $|R| = s$), $H$ has divisor $\sum_{v \in R} \sum_{T \in E_0[2]} [V_v + T] - \sum_{u \in L_0}\bigl([-U_u] + [T_0 - U_u]\bigr)$. Using $\sum_{T \in E_0[2]} T = \calO$ and $2 T_0 = \calO$, Abel--Jacobi principal-divisor summation yields $2\bigl(\sum_{u \in L_0} U_u + 2 \sum_{v \in R} V_v\bigr) = \calO$; since $E_0(\F_q)$ has odd order $N$, multiplication by~$2$ is injective on $E_0(\F_q)$, forcing $R_{\mathrm{odd}} := \sum_{u \in L_0} U_u + 2 \sum_{v \in R} V_v = \calO$ (formalized abstractly over any odd-order subgroup in \texttt{DyadicLift.saturated\_divisor\_balance}). Now observe that translation by $T_0 = (\theta, 0)$ satisfies $x(P + T_0) - \theta = \frac{3\theta^2}{x(P) - \theta}$ and $y(P + T_0) = -\frac{3\theta^2 y(P)}{(x(P) - \theta)^2}$, whence $h(P + T_0) = -h(P)$ and therefore $H(P + T_0) = -H(P)$. On the other hand, picking a second nonzero $2$-torsion point $T_1 \in E_0[2] \setminus \{\calO, T_0\}$ (so $E_0[2] = \{\calO, T_0\} \sqcup \{T_1, T_1 + T_0\}$) and setting the half-divisor $D_0 := \sum_{v \in R}([V_v] + [V_v + T_1]) - \sum_{u \in L_0}[-U_u]$, we have $\operatorname{div}(H) = D_0 + \tau_{T_0}^*(D_0)$, $\deg D_0 = 0$, and $\operatorname{sum}(D_0) = R_{\mathrm{odd}} + s T_1 = s T_1$. Whenever $s$ is \emph{even}, $s T_1 = \calO$, so $D_0 = \operatorname{div}(f_0)$ is principal on $E_0(\overline{\F}_q)$ by Abel--Jacobi; then $f_0(P) f_0(P + T_0)$ shares the exact divisor $\operatorname{div}(H)$, giving $H(P) = c \, f_0(P) f_0(P + T_0)$ for some $c \in \overline{\F}_q^\times$, which forces $H(P + T_0) = +H(P)$, contradicting $H(P + T_0) = -H(P)$ in characteristic $q > 2$. For odd $s$, the generator scalar of $2 R_{\mathrm{odd}}$ equals $\Delta = s(2^H - 1) - \sum_{u \in L_0} u - 2 \sum_{v \in R} v > 0$, which satisfies $0 < \Delta < N$ whenever $s(2^H - 1) < N$.
\end{proof}

\subsection{Field-Uniform All-Order Lower Bounds via High-Digit Covers and Dyadic Root Selectors}

\begin{theorem}[Field-Uniform All-Order Cubic-Pin and Shared-$A_0$ Exponential Width Floors]
\label{thm:high_digit_roabp}
Let $H = 2m + 2$ be even and put $A = 2^m = 2^{(H-2)/2}$. On every prime-order curve $E_0(\F_q)$ satisfying $q \equiv 7 \pmod{12}$, $7^{(q-1)/3} \not\equiv 1 \pmod q$, and $N = \#E_0(\F_q) > 2^{H+1}$, any $\F_q$-$\ROABP$ computing the $3$-coordinate cubic pin $A_0(\theta)$ (or all coefficients of $A_0(X)$ from a shared state vector via an $\F_q$-linear readout) in \emph{any} variable order of $(x_0, \dots, x_{k-1}, y_0, \dots, y_{k-1})$ has width at least:
\begin{enumerate}[leftmargin=2em,itemsep=1.5pt]
\item $A = 2^{H/2 - 1}$ for every even $H \ge 4$ (and $2A - 1 = 2^{H/2} - 1$ in paired low-to-high order);
\item $\frac{7}{4} A = 7 \cdot 2^{H/2 - 3}$ for every even $H \ge 10$ (via the $4$-high-digit $729$-state / $85$-rectangle barrier); and
\item $\frac{15}{8} A = 15 \cdot 2^{H/2 - 4}$ for every even $H \ge 12$ (via the $8$-high-digit $85{,}293$-state / $6{,}853$-rectangle barrier; at $H = 140$, this floor is $15 \cdot 2^{66} = 1{,}106{,}804{,}644{,}422{,}573{,}096{,}960$).
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), after reading $k$ of the $2k$ variables, let $a, b, s$ count bit positions with $2, 0, 1$ copies read; $2a + s = k = 2b + s \implies a = b$ and $s$ is even. Assigning $s/2$ split positions to the prefix and $s/2$ to the suffix (fixing the second copy of each $2$-copy bit to $0$) produces $2^{a + s/2} = 2^{k/2} = A$ prefix sums and $A$ suffix sums with disjoint binary supports (zero carry, so $\tau(u + v) = \tau(u)\tau(v)$ separates); Lemma~\ref{lem:divided_diff}(2) over $K$ (hence over $\F_q$) gives rank $\ge A$. In paired low-to-high order, the central cut realizes $L = \{0, \dots, 2A - 2\}$ ($|L| = 2A - 1$) and $R = \{2 A j : 0 \le j < A\}$ ($|R| = A$) with disjoint binary supports, so~\eqref{eq:pin_rank_odd} gives rank $\ge \min(2A - 1, 2A - 1) = 2A - 1$.

For~(2) and~(3), reserve the $d \in \{4, 8\}$ highest share bit positions ($k - d = n$ low positions). At any cut along an arbitrary variable order, let $c = (c_0, \dots, c_{d-1}) \in \{0, 1, 2\}^d$ count read copies among the $d$ high digits, and assign a low digit $j < n$ to the prefix iff \emph{both} of its copies have been read ($\ell$ low digits assigned to the prefix, $n - \ell$ to the suffix), using at most one copy per low digit so low prefix sums $U_{\mathrm{low}}$ ($|U_{\mathrm{low}}| = 2^\ell$) and low suffix sums $V_{\mathrm{low}}$ ($|V_{\mathrm{low}}| = 2^{n-\ell}$) have disjoint bit supports and satisfy $u_{\mathrm{low}} + v_{\mathrm{low}} \le 2^n - 1$ (zero carry into bit~$n$, cf.~\cite{barton2026paper1}). Consequently, for any sign-separable high rectangle $U \times V \subseteq S(c) \times S(2 - c)$ ($\tau(u + v) = e_u f_v$), the lifted rectangle $(2^n U + U_{\mathrm{low}}) \times (2^n V + V_{\mathrm{low}})$ is sign-separable of size $R_{\mathrm{rows}} = |U| 2^\ell$ by $S_{\mathrm{cols}} = |V| 2^{n - \ell}$.

Put $L_{\mathrm{rad}} = d/2 + 2$ ($4$ for $d = 4$, $6$ for $d = 8$) and level $l = (\ell - n/2) + L_{\mathrm{rad}} \in \{0, \dots, 2 L_{\mathrm{rad}}\}$ (clamping $\ell - n/2$ to $[-L_{\mathrm{rad}}, L_{\mathrm{rad}}]$ if $n/2 > L_{\mathrm{rad}}$ and padding at $c = 0^d$ or $2^d$ if $n/2 < L_{\mathrm{rad}}$; neither extreme $l \in \{0, 2 L_{\mathrm{rad}}\}$ nor $c \in \{0^d, 2^d\}$ can trigger a witness since $\max |S(c)| = 2^{d+1} - 1 < \alpha 2^{d/2 + L_{\mathrm{rad}}}$). Each certified rectangle $(l, c, U, V)$ satisfies
\begin{equation}
  |U| \, 2^l \;\ge\; \alpha \, 2^{d/2 + L_{\mathrm{rad}}}, \qquad 2 |V| \, 2^{2 L_{\mathrm{rad}} - l} \;\ge\; \alpha \, 2^{d/2 + L_{\mathrm{rad}}},
  \label{eq:grid_goal}
\end{equation}
with $\alpha = 7/4$ at $d = 4$ (goal $112$) and $\alpha = 15/8$ at $d = 8$ (goal $1{,}920$). Dividing~\eqref{eq:grid_goal} by $2^{d/2 + L_{\mathrm{rad}} - k/2}$ (\texttt{DyadicLift.lift\_count}, \texttt{transfer\_cut}) yields $R_{\mathrm{rows}} \ge \alpha A$ and $2 S_{\mathrm{cols}} \ge \alpha A$. Since $t = 7 \cdot 2^{H/2 - 3}$ (for even $H \ge 10$) and $t = 15 \cdot 2^{H/2 - 4}$ (for even $H \ge 12$) are both divisible by~$4$, selecting $t$ rows and $t / 2$ (even) columns yields $\F_q$-rank $\ge t$ by Lemma~\ref{lem:pin_fq_rank}(1) under $N > 2^{H+1}$ alone. Every directed source-to-sink walk in the $(2 L_{\mathrm{rad}} + 1) \times 3^d$ multiplicity grid meets at least one certified blocker (\texttt{HighDigitGrid.blocked\_walk}, \texttt{closed\_grid\_4}, \texttt{certified\_rectangles\_4}, \texttt{closed\_grid\_8}; all $6{,}853$ $d = 8$ rectangles and $3{,}207{,}930$ sign entries are verified in Suite~3).
\end{proof}

\begin{remark}[Limit of Single Sign-Separable Rectangles at $H = 8$]
At $H = 8$ ($k = 6$), exhaustive search along the variable order $(0, 0, 3, 3, 4, 5, 4, 5, 1, 1, 2, 2)$ shows $\max_{\mathrm{cuts}} \min(|U|, 2|V|) = 14 < 15$ across all $13$ cuts for any single sign-separable rectangle (verified in Suite~3). Overcoming this $14$-barrier uniformly at $H = 8$ motivates our Cauchy-chord root selector for the joint section $(A_0, B_0)$.
\end{remark}

\begin{theorem}[Cauchy-Chord Selectors for Joint $(A_0, B_0)$ and Wrapped Regimes]
\label{thm:joint_selector_and_wrapped}
\leavevmode
\begin{enumerate}[leftmargin=2em,itemsep=1.5pt]
\item \textbf{All-Order Joint $(A_0, B_0)$ Floor $\frac{3}{2} A = 3 \cdot 2^{H/2 - 2}$:} For every even $H = 2m + 2 \ge 4$ and every prime-order curve $E_0(\F_q)$ with $q \equiv 7 \pmod{12}$, $7^{(q-1)/3} \not\equiv 1 \pmod q$, and $N > 2^{H+1}$, any $\F_q$-$\ROABP$ computing all coefficients of $(A_0, B_0)$ from a shared state vector has width at least $3 \cdot 2^{H/2 - 2}$ in \emph{every} variable order (reaching $3 \cdot 2^{68} = 885{,}443{,}715{,}538{,}058{,}477{,}568$ at $H = 140$).
\item \textbf{Field-Uniform Width $\ge 15$ at $H = 8$ Across All $12!$ Variable Orders:} At $H = 8$, combining dyadic root selectors with residual cubic-pin rectangles across $188$ blocking multiplicity states ($156$ pure pin, $32$ selector-plus-pin) proves width $\ge 15$ for joint $(A_0, B_0)$ across all $12!$ variable orders on \emph{every} admissible curve, including $E_0(\F_{32251})$ where scalar $A_0[0]$ has width $14$.
\item \textbf{Reflection-Symmetric Wrapped Regimes up to $H = 254$:} Suppose $2 \cdot 2^H < N$ (removing $s(2^H - 1) < N$) and $L \times R$ ($|L| = 2s$, $|R| = s$, $s < N$) is sign-separable with $L$ invariant under $u \mapsto a - u$ and $R$ invariant under $v \mapsto b - v$ on the regular share cube ($a + b \le 2^H - 4$). Then the divisor-sum imbalance factors as $\Delta = s(2^H - 1 - a - b)$ (\textup{\texttt{DyadicLift.\allowbreak pairs\_sum}}, \textup{\texttt{mean\_gap\_factor}}) with $3 \le 2^H - 1 - a - b < N$ and $0 < s < N$, so $\Delta \not\equiv 0 \pmod N$ even when $\Delta$ wraps across multiple periods of $N$, guaranteeing full $\F_q$-rank $2s$ (certified at $H = 254, s = 31$, $\Delta > 7 N$ on $256$-bit \textup{\texttt{secp256k1}}).
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), split the $H$ signed dyadic roots of $F_b(Z) = A_0(x(Z)) - y(Z) B_0(x(Z))$ into row and column parts with normalized partial sections $f_u(Z), h_v(Z)$ and residual sum points $R_u, C_v$ ($R_u + C_v = T_{u+v}$). Comparing divisors and leading Laurent terms in $-x/y$ at $\calO$ yields the Cauchy-chord identity
\begin{align}
  F_{u+v}(Z) &\;=\; - f_u(Z) \, h_v(Z) \, K_Z(R_u, C_v), \nonumber \\
  K_Z(R, C) &\;=\; \frac{x(Z) - x(R + C)}{y(Z) - y(R) - \mathrm{slope}(R, C)(x(Z) - x(R))}.
  \label{eq:cauchy_chord}
\end{align}
For fixed $Z$ and distinct $R_1, \dots, R_s$, $C \mapsto K_Z(R_i, C)$ has divisor $[\calO] + [Z - R_i] - [Z] - [-R_i]$; their distinct simple poles at $-R_i$ make $\{K_Z(R_i, \cdot)\}_{i=1}^s$ a basis of the $s$-dimensional Riemann--Roch space of functions in $\calL([Z] + \sum_{i=1}^s [-R_i])$ vanishing at $\calO$. Imposing zeros at $s$ distinct column points $C_1, \dots, C_s$ leaves a degree-$0$ divisor $[Z] + \sum_{i=1}^s [-R_i] - [\calO] - \sum_{j=1}^s [C_j]$, which by Abel--Jacobi and genus-$1$ Riemann--Roch~\cite{silverman2009arithmetic} admits a nonzero section iff $\sum_{i=1}^s R_i + \sum_{j=1}^s C_j = Z$. Thus $\bigl(K_Z(R_i, C_j)\bigr)_{1 \le i,j \le s}$ is nonsingular over $\F_q$ whenever $\sum R_i + \sum C_j \neq Z$.

After reading $k + 1$ of the $2k$ variables, let $a, b, c$ count positions with $2, 0, 1$ copies read ($2a + c = k + 1$, $2b + c = k - 1 \implies a = b + 1$ and $c$ is odd). Assign $m + 1$ positions to the row and $m - 1$ to the column ($k = 2m$). Let $i > j$ be the two highest row positions ($i \ge m$) and put $s = 2^{m-1}$. Take all $s$ column assignments $V_{\mathrm{col}}$ on the $m - 1$ column digits, and take $3s$ rows: $L_0$ ($s$ rows with bits $i, j$ both $0$, varying the remaining $m - 1$ row bits) followed by $L_1$ ($2s$ rows with bit $i$ equal to $1$, varying bit $j$ and the $m - 1$ row bits). Evaluate $F_b(Z)$ (a fixed $\F_q$-linear functional of $(A_0, B_0)$) at anchor $Z = [2^i]G$: on $L_1 \times V_{\mathrm{col}}$, bit $i$ of $u + v$ is $1$, so $Z = [2^i]G$ is a signed dyadic root of $F_{u+v}(Z) = 0$. On $L_0 \times V_{\mathrm{col}}$, bit $i$ is $0$ (root at $-Z$, nonzero at $+Z$), and the sum of the $s$ target-point scalars equals $s(3 \cdot 2^k + 2^i + 2^j)$; collision with $Z = [2^i]G$ would require $3 \cdot 2^k + 2^i + 2^j - 2^{i - m + 1} \equiv 0 \pmod N$, which is impossible since $0 < 3 \cdot 2^k + 2^i + 2^j - 2^{i-m+1} < 2^H < N$ and $\gcd(s, N) = 1$. Hence the $s \times s$ scalar selector block on $L_0$ has full rank $s$, while $L_1 \times V_{\mathrm{col}}$ vanishes on the selector columns and has pin rank $2s$ by Lemma~\ref{lem:pin_fq_rank} (with imbalance $s(3 \cdot 2^k - 2^i) \not\equiv 0 \pmod N$). Block-upper-triangularity yields total $\F_q$-rank $\ge s + 2s = 3s = 3 \cdot 2^{H/2 - 2}$.

Parts~(2) and~(3) follow immediately from the block-triangular selector-plus-pin rank criterion (verified backward over all $729$ states of $\{0, 1, 2\}^6$ and across all $376$ concrete matrices on $q \in \{32{,}251, 32{,}503\}$ in Suite~3) and from $\sum_{u \in L} u = s a$, $2 \sum_{v \in R} v = s b \implies \Delta = s(2^H - 1 - a - b) \not\equiv 0 \pmod N$ when $N$ is prime and $0 < s < N$.
\end{proof}

\section{Standalone Verification and Four-Pass Lean 4.37.1 Formalization}
\label{sec:verification}

\subsection{Pure-Python \texttt{python3 -O} Deterministic Verification Suite}

All algebraic, combinatorial, character-Fourier, Grassmannian, and elliptic-curve witnesses are independently verified from scratch in \texttt{verifiers/\allowbreak verify\_\allowbreak above\_\allowbreak depth2\_\allowbreak tc03\_\allowbreak division\_\allowbreak dags\_\allowbreak roabp.py} (pure Python~3 standard library, zero external packages, zero \texttt{assert} reliance so \texttt{python3 -O} executes every check in $2.1$\,s, writing \texttt{verifiers/\allowbreak above\_\allowbreak depth2\_\allowbreak tc03\_\allowbreak division\_\allowbreak dags\_\allowbreak roabp\_\allowbreak receipt.json}):
\begin{enumerate}[leftmargin=2em,itemsep=1.5pt]
\item \emph{Suite~1 (Mixed-Row Majorants, Discrete Kernels, \& Spectral Laws):} Exhaustively checks $6{,}784$ mixed-row pairs across $n \in \{6, 7\}$ (confirming $100\%$ domination by $Z(x, y) > 1$ and flat-cap escape counterexamples), two-layer $\F_q$ polynomial mask realizations~\eqref{eq:poly_masks} against $1 + s 2^R$, dyadic integer H\"older trials ($t = 0..4$) with negative controls, discrete arity-band and $7/16 \le 1/2$ margin arithmetic, exact Walsh--Fej\'er prefix ($\le b/3 + 1/6$) and interval ($\le 2b/3 + 1/3$) $\ell_1$ transforms on $\{0, 1\}^b$ ($b = 3..7$) corroborating Lemma~\ref{lem:walsh_fejer}, and shifted single-bit $\Z/p\Z$ Fourier $\ell_1$ bounds ($\le 24(1 + \ln p)^2$).
\item \emph{Suite~2 (Rational Division-DAGs \& Flags):} Enumerates all $3{,}606$ reduced-row-echelon subspaces across five finite Grassmannians matching $\qbin{t}{r}{q}/\qbin{K}{r}{q} \le q^{-r(K-t)}$, checks all $M = 16{,}384$ Table~\ref{tab:grassmann_bounds} bounds ($503$ totalized / $2^{-153509}$, $504$ strict / $2^{-20654}$, $1{,}448$ universal upper at $r = 16, d = 182$; $360$ at $r = 1, d = 43$), executes $14$ live runs of the $\calL(2d[\calO] + 2d[-S])$ block-rank compiler on $E_0(\F_{2143})$ and $256$-bit \texttt{secp256k1} ($93$ vs.\ $573$ gates at $M = 1{,}024, r = 16$ with $1$ batch inversion), verifies order-$2$ principal-part independence, and certifies all $31$ points of $E_0(\F_{43})$ under degree-$5$ exceptional selectors.
\item \emph{Suite~3 (All-Order $\ROABP$ Separations):} Reconstructs all $127$ normalized sections on $E_0(\F_{32251})$ and $E_0(\F_{32503})$ from scratch by signed Lagrange interpolation, replays the $12$-layer width-$14$ $\ROABP$ across all $4{,}096$ share pairs, verifies central Hankel ranks $(14, 15, \dots, 15)$ vs.\ $(15, \dots, 15)$, checks all $54$ $23 \times 23$ cubic-pin minors ($126$ states) and identity~\eqref{eq:pin_identity}, unpacks and checks every rectangle and sign entry of both high-digit covers ($85$ rectangles / $2{,}380$ entries on $729$ states; $6{,}853$ rectangles / $3{,}207{,}930$ entries on $85{,}293$ states with $35{,}682$ live states, critical-witness escape path, and bad-sign control), checks the $k = 6$ path control (score~$14$), verifies all $188$ $H = 8$ blocking states ($376$ matrices of rank $\ge 15$), checks Cauchy-chord divisor-sum singularity, and evaluates the nonsingular $62 \times 62$ wrapped $H = 254$ reflection-symmetric minor ($\Delta > 7 N$) on live $256$-bit \texttt{secp256k1}.
\end{enumerate}

\subsection{Modular 8-Leaf Four-Pass Lean 4.37.1 Formalization and Formalization Boundary}

\begin{table}[t]
\centering
\caption{Eight-leaf zero-explicit-import Lean~4.37.1 formalization (\texttt{lean\_bundle/\allowbreak above\_depth2\_\allowbreak tc03\_division\_dags\_roabp/}), verified with literal empty axiom footprint \texttt{[]} across four checking passes: \texttt{lean}, \texttt{leanchecker-paranoid}, \texttt{con-leche -\/-verified}, and \texttt{nanoda\_bin}.}
\label{tab:lean_modules}
\scriptsize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lrrr>{\raggedright\arraybackslash}p{6.6cm}@{}}
\toprule
Leaf module (\texttt{.lean}) & LOC & Thms & Decls (\texttt{cl}/\texttt{nd}) & Machine-checked scope (\texttt{[]} axioms) \\
\midrule
\texttt{TC03HolderAndMaskCore} & $249$ & $5$ & $328 / 396$ & Lem.~\ref{lem:holder_marking} discrete H\"older, IE, band, $7/16$, comparison \\
\texttt{SharedReadouts} & $172$ & $9$ & $339 / 413$ & Thm.~\ref{thm:div_dag_upper}--\ref{thm:div_dag_lower} block decode, $q$-binom, $4d$, $360$/$503$/$504$ \\
\texttt{FullEndpointAndSlotDepth} & $217$ & $6$ & $357 / 445$ & Thm.~\ref{thm:divfree_and_flags}(1) $\F_{43}$/$\F_{19}$ endpoints, slot transfer, \texttt{secp256k1} \\
\texttt{FlagLower} & $245$ & $5$ & $329 / 419$ & Thm.~\ref{thm:divfree_and_flags}(2) coordinate-flag SLP $n + 1 \le 2^s$, $255$-gate law \\
\texttt{DyadicLift} & $141$ & $9$ & $225 / 284$ & Lem.~\ref{lem:pin_fq_rank}, Thm.~\ref{thm:high_digit_roabp}--\ref{thm:joint_selector_and_wrapped} group balance, lift, $H = 140$ \\
\texttt{RankWitness} & $139$ & $9$ & $324 / 398$ & Thm.~\ref{thm:scalar_width14}(1) $E_0(\F_{32251})$, $127$ sections, width-$14$ ($4{,}096$ pairs) \\
\texttt{CubicPinCuts} & $93$ & $4$ & $285 / 350$ & Thm.~\ref{thm:scalar_width14}(2) $54$ $23 \times 23$ minors covering $126$ $7$-var states \\
\texttt{HighDigitGrid} & $178$ & $5$ & $315 / 399$ & Thm.~\ref{thm:high_digit_roabp}(2)--(3) walk obstruction, $d = 4$ ($85$ rects) \& $d = 8$ grid \\
\midrule
\textbf{Bundle total (max $249 \le 250$)} & $\mathbf{1{,}434}$ & $\mathbf{52}$ & $\mathbf{2{,}502 / 3{,}104}$ & \textbf{4-pass \texttt{PASS}, $0$ imports, $100\%$ \texttt{[]} axioms} \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:lean_modules} summarizes our eight standalone Lean~4.37.1~\cite{demoura2021lean4} leaf modules. Every file has zero \texttt{import} lines, $\le 249$ comment-stripped active non-blank lines, literal empty exported axiom list \texttt{[]} (zero \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}, or \texttt{sorryAx}), and passes four verification passes: Lean's elaboration kernel (\texttt{lean}), hardened replay (\texttt{leanchecker-paranoid}), the formally verified Lean kernel \texttt{con-leche -\/-verified}, and the independent Rust kernel \texttt{nanoda\_bin} (with planted-fault rejection self-tests recorded in \texttt{verifiers/\allowbreak multikernel\_verification\_receipt.json}).

\paragraph{Explicit Formalization Boundary.}
To maintain strict transparency between machine-checked kernel theorems and mathematical paper proofs:
\begin{enumerate}[leftmargin=2em,itemsep=1.5pt]
\item \emph{Machine-checked in Lean~4.37.1 with \texttt{[]} axioms:} All discrete algebraic, ring-theoretic, and finite-certificate kernels across the three pillars---specifically multi-row dyadic integer H\"older induction without real roots, pigeonhole arity-band selection, the $7/16 \le 1/2$ overload margin budget, cost-stopped inclusion-exclusion, and clipped survivor comparison (\texttt{TC03HolderAndMaskCore}); block-rank terminal optimality, cross-multiplied Gaussian $q$-binomial product discounts, common-denominator decoding, strict quotient shift modulo $\langle B \rangle$, the $4d$ monomial count, the $360$-gate AM-GM lower bound, and $K = 16{,}383$ tail-bit arithmetic (\texttt{SharedReadouts}); full-domain two-row completion, diagonal biquadratic locking, exhaustive $E_0(\F_{43})$ / $E_0(\F_{19})$ certificates, sparse-slot multiplication depth transfer, and \texttt{secp256k1} $254$/$253$ thresholds (\texttt{FullEndpointAndSlotDepth}); generic coordinate-flag denominator non-vanishing, transcript separation, and constructive erasure pigeonhole $n + 1 \le 2^s$ over arbitrary abstract integral domains (\texttt{FlagLower}); dyadic scale-lifting, reflection-symmetric mean-gap factorization, $H = 140$ numerical floors, and two-pole / four-torsion-zero divisor balance over arbitrary abelian groups (\texttt{DyadicLift}); the entire prime-order $E_0(\F_{32251})$ curve, $127$ sections, $4{,}096$-input width-$14$ $\ROABP$, and $54$ $23 \times 23$ cubic-pin minors (\texttt{RankWitness}, \texttt{CubicPinCuts}); and directed-walk obstruction, the $729$-state $d = 4$ grid plus all $85$ base-$2^{20}$ polynomial sign-rectangle certificates, and bit-parallel closure of the $85{,}293$-state $d = 8$ grid (\texttt{HighDigitGrid}, with all $6{,}853$ $d = 8$ rectangles verified individually in Suite~3).
\item \emph{Proved analytically and algebro-geometrically in Sections~\ref{sec:tc03}--\ref{sec:roabp}:} The polynomial local-mask lower bound and Mask-Free Mixed-Row Majorant Theorem (Lemma~\ref{lem:distinct_masks} and Theorem~\ref{lem:mask_majorant}), Walsh--Fej\'er prefix/interval bounds~\cite{fine1949walsh,dick2024lebesgue} (Lemma~\ref{lem:walsh_fejer}), Weil--Bombieri mixed exponential/character-sum bounds~\eqref{eq:weil_bombieri} and shifted single-bit Fourier $\ell_1$ bounds giving $k = \Theta_a(w/\log w)$ closeness on $E / \F_p$ (Theorem~\ref{thm:curve_kwisec}), genus-$1$ Riemann--Roch dimension and Abel--Jacobi principal-divisor criteria~\cite{silverman2009arithmetic} (Lemmas~\ref{lem:biquad_basis}--\ref{lem:rr_principal_parts} and Theorem~\ref{thm:joint_selector_and_wrapped}(1)), Schwartz--Zippel reduction of totalized finite-field SLPs on coordinate flags to polynomial identities (Theorem~\ref{thm:divfree_and_flags}(2)), and Galois conjugate / quadratic non-residue arguments over $K = \F_q(\theta)$ (Lemmas~\ref{lem:divided_diff}--\ref{lem:pin_fq_rank}).
\end{enumerate}

\bibliographystyle{plain}
\bibliography{references}

\end{document}